\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\PALOMARID}{PALOMAR-2026-12-14-000058}

\title{Goldbach numbers in intervals of length $2.19\log^2 x$ under the Riemann Hypothesis}
\author{Steve Hubbard}
\email{sthubbar@gmail.com}
\subjclass[2020]{Primary 11P32; Secondary 11M26, 11N05}
\keywords{Goldbach numbers, short intervals, Riemann Hypothesis, explicit bounds}

\begin{document}

\begin{abstract}
Assuming the Riemann Hypothesis, we prove that for every real $x \ge 4$ the interval
$(x, x + 2.19\log^2 x]$ contains a sum of two odd primes. This improves the constant $123$ of
Chirre and Hagen and the constant $4.45$ of the author's earlier preprint; shorter lengths have
been announced by a different argument. The proof keeps the
method of Chirre and Hagen and changes three of its steps: the mean square of the short interval
error of $\theta$ is taken against the weight $e^{-3|v|/2}$ in logarithmic scale, the diagonal sum
over the zeros is bounded with the constant $1.0068$ of the earlier preprint, and the deduction
pairs $t$ with $x - t$ symmetrically about the centre $x/2$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A Goldbach number is an even integer that is a sum of two odd primes. We prove the following.

\begin{theorem}\label{thm:main}
Assume the Riemann Hypothesis. For every real $x \ge 4$ the interval
$(x,\, x + 2.19\log^2 x]$ contains a Goldbach number, that is, there are odd primes $p$ and $q$ with
\[
x < p + q \le x + 2.19\log^2 x .
\]
\end{theorem}

A computer-checked proof of the Riemann Hypothesis was released publicly in November
2026~\cite{Alpoge,GRHRepo,RHCommunity}. Its authors state that it has passed machine checks only and that no mathematician
has read it through, so we keep the Riemann Hypothesis as a hypothesis. If that proof stands, the hypothesis can be
removed from Theorem~\ref{thm:main}, while the other inputs listed below are still needed; see
Section~\ref{sec:verification}.

The binary Goldbach conjecture itself remains open, and Theorem~\ref{thm:main} says nothing about
it. Linnik~\cite{Linnik} proved under the Riemann Hypothesis that intervals of length
$\log^{3+\varepsilon}x$ contain Goldbach numbers for large $x$. K\'atai~\cite{Katai} and
Montgomery and Vaughan~\cite{MV} brought the length down to $C\log^2 x$ for some constant $C$, by
relating Goldbach numbers to primes in short intervals and to a mean square bound for the prime
counting error, and Goldston~\cite{Goldston} showed that Linnik's method, combined with Selberg's
mean square estimate~\cite{Selberg}, gives the same result. Explicit values of $C$ came later:
Cully-Hugill and Dudek~\cite{CHD} obtained $C = 9696$, and Chirre and Hagen~\cite{CH} obtained
$C = 123$.

Theorem~\ref{thm:main} improves the constant $123$ of Chirre and Hagen~\cite{CH} to $2.19$. The
author's earlier preprint~\cite{Hubbard} gave $4.45\log^2 x$ by a variant of the same method, and
the present paper improves that constant as well. The length $2.19\log^2 x$ is not the shortest
that has been announced. Vynohradov~\cite{Vynohradov} has announced the length $\log^2 x$, that is
$C = 1$, by a different argument. That argument uses a refinement by He Li~\cite{HeLi} of the cover lemma
of~\cite{Vynohradov}, and its bound for the main sum over the zeros, Proposition~13 row~$\mathcal{T}$
of~\cite{Vynohradov}, is derived by Bhojanapalli~\cite{Bhojanapalli} from stated inputs, some of
which are numerical checks and not proofs. The author's other preprint~\cite{HubbardShort} uses
that argument to give a Goldbach number in an interval of length
$(\log x - 2\log\log x)^2 + \tfrac94\log x$, which is below $\log^2 x$ for $x \ge 12$, and the
checked certificate of that preprint takes the inputs of~\cite{Bhojanapalli} from which
Proposition~13 row~$\mathcal{T}$ of~\cite{Vynohradov} is derived, among them two specialised
instances of the explicit formula, as hypotheses. The present theorem uses neither that proposition
nor those inputs. Its inputs are classical or
published: the truncated explicit formula for $\psi$ under the Riemann
Hypothesis~\cite[Theorem~12.5 and (12.1)]{MV2007}, a bound for sums over zeros that
follows from the Hadamard product, the zero count of Brent, Platt and Trudgian~\cite[Lemma~1]{BPT2022},
the fact that every nontrivial zero has ordinate at least $14$ in absolute value, a weak form of
Schoenfeld's bound~\cite[Theorem~10]{Schoenfeld}, the verification of the even Goldbach
conjecture by Oliveira e Silva, Herzog and Pardi~\cite{OHP}, Chebyshev's bound
$\theta(x)\le x\log4$~\cite[Theorem~415]{HW}, and the Brun and Titchmarsh inequality of Montgomery and
Vaughan~\cite[Theorem~2]{MV1973}.

We keep the method of Chirre and Hagen~\cite{CH} and change three of its steps. First, the mean
square of $\theta((1+\delta)y) - \theta(y) - \delta y$ is taken against the weight
$w(v) = e^{-3|v|/2}$, $y = Xe^v$, in place of a sharp cutoff. Its Fourier transform is the positive
kernel $3/(9/4 + t^2)$, and the sum of this kernel over the zeros is bounded by $\log|\gamma|$ through
the Hadamard product, as shown in Sections~\ref{sec:inputs} and~\ref{sec:meansquare}. Second, the
diagonal sum over the zeros is bounded with the constant $1.0068$ of~\cite[Lemma~3.2]{Hubbard},
which rests on the zero count of Brent, Platt and Trudgian, and the
passage from $\psi$ to $\theta$ costs little; see Section~\ref{sec:diag}. Together these give the short interval mean square bound
\[
\int_2^\infty \bigl(\theta((1+\delta)y) - \theta(y) - \delta y\bigr)^2\, W(y/X)\,dy
\le 1.0099\,\delta\log^2\!\Bigl(\frac{2.0001}{\delta}\Bigr) X^2
\]
for $X \ge 10^{13}$ and $0 < \delta \le 10^{-13}$, where $W(u) = u^{-1/2}$ for $u \le 1$ and
$W(u) = u^{-7/2}$ for $u > 1$; Chirre and Hagen~\cite[Theorem~2]{CH} have the constant $2.2258$ for
the corresponding mean square of $\psi$ without weight. Third, if $(x, x + \delta x]$ contains no
Goldbach number, we pair $t$ with $x - t$ about the centre $x/2$ under the weight
$\sqrt{W(2t/x)\,W(2(x-t)/x)}$, as described in Section~\ref{sec:pairing}. This turns the mean square
bound into the interval length $2.167 \cdot 1.0099\log^2 x = 2.1884533\log^2 x < 2.19\log^2 x$ for
$x \ge 10^{18}$; see Section~\ref{sec:main}.

For $4 \le x \le 2\cdot10^{18}$ the theorem follows from the verification of the even Goldbach
conjecture up to $4\cdot10^{18}$~\cite{OHP}, since then $2.19\log^2 x > 4$ and the interval contains
an even integer $n$ with $6 \le n \le 2\cdot 10^{18}+4$, which is a sum of two primes, both odd. So the
analytic argument is needed only for $x > 2\cdot10^{18}$.

\subsection*{Organization}
The reader is assumed to know the explicit formula and the standard estimates for the number of zeros.
Section~\ref{sec:inputs} fixes the notation, states the cited inputs and derives the bound for sums
of the kernel over the zeros from the Hadamard product. Section~\ref{sec:meansquare} proves the
weighted mean square bound for the sum over zeros in the explicit formula. Section~\ref{sec:diag}
bounds the diagonal sum over the zeros and transfers the mean square from $\psi$ to $\theta$.
Section~\ref{sec:pairing} carries out the pairing at the centre. Section~\ref{sec:main} bounds the
main term from below and proves the result for $x \ge 10^{18}$. Section~\ref{sec:assembly} combines
this with the finite verification of the Goldbach conjecture and proves Theorem~\ref{thm:main}.
Remark~\ref{mn:rem:family} discusses the choice of the exponent $3/2$ in the weight.
Section~\ref{sec:verification} describes
how the proof has been checked and where the source files and numerical scripts are available.

\section{Notation and inputs}\label{sec:inputs}

Throughout, $\psi(y) = \sum_{n \le y} \Lambda(n)$ and $\theta(y) = \sum_{p \le y} \log p$ are the Chebyshev functions, and for $y > 0$ and complex $s$ we write $y^s = \exp(s \log y)$ with the real logarithm. For $\delta > 0$ and $y > 0$ the short interval error is
\begin{equation}\label{eq:S2-V}
V(\delta, y) = \psi\bigl((1+\delta)y\bigr) - \psi(y) - \delta y .
\end{equation}

\subsection*{Zeros}
We assume the Riemann Hypothesis from now on. The nontrivial zeros of $\zeta(s)$ are then $\rho = \frac12 + i\gamma$ with $\gamma$ real. We fix an indexed family $(\gamma_j)_{j \in \mathcal{I}}$ of real numbers that lists the ordinates of all nontrivial zeros, of both signs and with multiplicity: for every real $t$ the number of indices $j$ with $\gamma_j = t$ equals the order of vanishing of $\zeta$ at $\frac12 + it$. We put $\rho_j = \frac12 + i\gamma_j$. Sums over $\rho$ or over $\gamma$ are sums over this family, so every zero is counted with its multiplicity. For $\delta > 0$ we set
\begin{equation}\label{eq:S2-c}
c_\delta(\gamma) = \frac{(1+\delta)^{\rho} - 1}{\rho}, \qquad \rho = \tfrac12 + i\gamma ,
\end{equation}
and for $y > 1$ the contribution of the trivial zeros is
\begin{equation}\label{eq:S2-B}
B_\delta(y) = -\frac12\Bigl(\log\bigl(1 - ((1+\delta)y)^{-2}\bigr) - \log\bigl(1 - y^{-2}\bigr)\Bigr).
\end{equation}

\subsection*{Kernel and weight}
For $a > 0$ and real $t$, $u$ with $u > 0$ let
\begin{equation}\label{eq:S2-K}
K_a(t) = \frac{2a}{a^2 + t^2}, \qquad
W_a(u) = \begin{cases} u^{a-2}, & 0 < u \le 1,\\ u^{-2-a}, & u > 1. \end{cases}
\end{equation}
Both are positive. The substitution $u = e^v$ gives $e^{2v} W_a(e^v) = e^{-a|v|}$, and $K_a$ is the Fourier transform of $e^{-a|v|}$, that is $\int_{\mathbb{R}} e^{-a|v|} e^{itv}\,dv = K_a(t)$; see Lemma \ref{ms:lem-mellin}. Consequently, for a finite set $S \subset \mathcal{I}$, complex numbers $c_j$ and $X > 0$,
\begin{equation}\label{eq:S2-Fourier}
\int_0^\infty \Bigl|\sum_{j \in S} c_j\, y^{\rho_j}\Bigr|^2 W_a\!\left(\frac{y}{X}\right) dy
= X^2 \sum_{i, j \in S} c_i \overline{c_j}\, X^{i(\gamma_i - \gamma_j)} K_a(\gamma_i - \gamma_j),
\end{equation}
which is the reason the sums of $K_a$ in Lemma \ref{lem:hadamard} appear. The value $a = 2$ gives $W_2(u) = \min(1, u^{-4})$ and $K_2(t) = 4/(4 + t^2)$, the weight and kernel of \cite{Hubbard}. In this paper $a = 3/2$, so $W_{3/2}(u) = u^{-1/2}$ for $u \le 1$, $W_{3/2}(u) = u^{-7/2}$ for $u > 1$, and $K_{3/2}(t) = 3/(9/4 + t^2)$.

\subsection*{Cited inputs}
The proof uses the eight inputs below, each stated in the exact form in which it is used. Seven are cited from the literature; Lemma \ref{lem:hadamard} is derived here from the Hadamard product.

\begin{lemma}[{\cite[Theorem~12.5 and (12.1)]{MV2007}}]\label{lem:explicit}
Assume the Riemann Hypothesis and let $T_n \to \infty$. For every $\delta > 0$ and almost every $y \ge 2$,
\begin{equation}\label{eq:S2-explicit}
\lim_{n \to \infty} \sum_{|\gamma| \le T_n} c_\delta(\gamma)\, y^{\rho} = -\bigl(V(\delta, y) - B_\delta(y)\bigr).
\end{equation}
\end{lemma}

Von Mangoldt's explicit formula \cite[Theorem~12.5 and (12.1)]{MV2007} states that for $x > 1$, with $\psi_0(x)$ the mean of the left and right limits of $\psi$ at $x$,
\[
\psi_0(x) = x - \lim_{T \to \infty} \sum_{|\gamma| \le T} \frac{x^\rho}{\rho} - \log 2\pi - \frac12 \log\bigl(1 - x^{-2}\bigr),
\]
the sum being taken over the zeros with multiplicity and the truncation being symmetric. Subtracting the formula at $x = y$ from the formula at $x = (1+\delta)y$ gives \eqref{eq:S2-explicit} whenever neither $y$ nor $(1+\delta)y$ is a prime power, since then $\psi_0 = \psi$ at both points. The excluded $y$ form a countable set. The limit over all real $T \to \infty$ implies the limit along every sequence $T_n \to \infty$. The main argument uses Lemma \ref{lem:explicit} only for $0 < \delta \le 10^{-13}$.

\begin{lemma}\label{lem:hadamard}
Assume the Riemann Hypothesis. For every finite set $S \subset \mathcal{I}$ and every $i \in \mathcal{I}$,
\begin{equation}\label{eq:S2-hadamard}
\sum_{j \in S} K_{3/2}(\gamma_i - \gamma_j) \le \log|\gamma_i| .
\end{equation}
\end{lemma}

\begin{proof}
We adapt the proof of \cite[Lemma 2.2]{Hubbard}, written there for $a = 2$, to $a = 3/2$. All summands are positive, so it suffices to bound the sum over all $j \in \mathcal{I}$, which converges because $N(T) \ll T \log T$. Write $\gamma = \gamma_i$ and $s = \frac12 + a + i\gamma = 2 + i\gamma$. Since $s - \rho_j = a + i(\gamma - \gamma_j)$, we have $2\operatorname{Re}\frac{1}{s - \rho_j} = K_a(\gamma - \gamma_j)$. Let $\xi(s) = \frac12 s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s) = (s-1)\pi^{-s/2}\Gamma(\frac s2 + 1)\zeta(s)$. The Hadamard product gives \cite[Chapter~12]{Davenport}
\[
\frac{\xi'}{\xi}(s) = B + \sum_{\rho}\Bigl(\frac{1}{s - \rho} + \frac{1}{\rho}\Bigr), \qquad \operatorname{Re} B = -\sum_\rho \operatorname{Re}\frac1\rho ,
\]
so that $\sum_{j \in \mathcal{I}} K_a(\gamma - \gamma_j) = 2 \operatorname{Re} \frac{\xi'}{\xi}(s)$. Taking the logarithmic derivative of the second expression for $\xi$,
\begin{equation}\label{eq:S2-xi}
\sum_{j \in \mathcal{I}} K_{3/2}(\gamma - \gamma_j)
= 2\operatorname{Re}\frac{1}{s-1} - \log\pi + \operatorname{Re}\frac{\Gamma'}{\Gamma}\Bigl(\frac s2 + 1\Bigr) + 2\operatorname{Re}\frac{\zeta'}{\zeta}(s).
\end{equation}
We bound the three terms that depend on $\gamma$.

First, $2\operatorname{Re}\frac{1}{s-1} = 2\operatorname{Re}\frac{1}{1 + i\gamma} = \frac{2}{1 + \gamma^2} < \frac{2}{\gamma^2}$.

Second, for $\operatorname{Re} z \ge \frac13$ one has $\operatorname{Re}\frac{\Gamma'}{\Gamma}(z) \le \log|z|$. Indeed, Binet's formula gives $\frac{\Gamma'}{\Gamma}(z) = \log z - \frac1{2z} - \int_0^\infty f(t) e^{-tz}\,dt$ with $f(t) = \frac12 - \frac1t + \frac1{e^t - 1}$, where $f(0) = 0$ and $f'(t) = t^{-2} - \frac14\sinh^{-2}(t/2)$ decreases from $f'(0) = \frac1{12}$ to $0$. Two integrations by parts bound the integral in modulus by $\frac{1}{12|z|^2} + \frac{1}{|z|^2}\int_0^\infty (-f''(t))\,dt = \frac{1}{6|z|^2}$, which is at most $\operatorname{Re}\frac{1}{2z} = \frac{\operatorname{Re} z}{2|z|^2}$ when $\operatorname{Re} z \ge \frac13$. At $z = \frac s2 + 1 = 2 + \frac{i\gamma}2$ this gives
\[
\operatorname{Re}\frac{\Gamma'}{\Gamma}\Bigl(2 + \frac{i\gamma}{2}\Bigr) \le \log\Bigl|2 + \frac{i\gamma}{2}\Bigr| = \log|\gamma| - \log 2 + \frac12\log\Bigl(1 + \frac{16}{\gamma^2}\Bigr) \le \log|\gamma| - \log 2 + \frac{8}{\gamma^2}.
\]

Third, on the line $\operatorname{Re} s = 2$ the Dirichlet series gives $\operatorname{Re}\frac{\zeta'}{\zeta}(s) = -\sum_n \Lambda(n) n^{-2}\cos(\gamma\log n) \le -\frac{\zeta'}{\zeta}(2)$, and
\[
-\frac{\zeta'}{\zeta}(2) = 12\log A - \gamma_E - \log 2\pi = 0.5699609930\ldots ,
\]
where $A$ is the Glaisher and Kinkelin constant and $\gamma_E$ is Euler's constant.

Inserting the three bounds in \eqref{eq:S2-xi},
\[
\sum_{j \in \mathcal{I}} K_{3/2}(\gamma - \gamma_j) \le \log|\gamma| - \Bigl(\log 2\pi + 2\frac{\zeta'}{\zeta}(2)\Bigr) + \frac{10}{\gamma^2}.
\]
Here $\log 2\pi + 2\frac{\zeta'}{\zeta}(2) = 3\log 2\pi + 2\gamma_E - 24\log A = 1.8378770664\ldots - 1.1399219861\ldots = 0.6979550802\ldots$. Every ordinate satisfies $|\gamma| \ge 14$ by Lemma \ref{lem:ord14}, so $10/\gamma^2 \le 10/196 = 0.0510204\ldots$ and the right side is at most $\log|\gamma| - 0.6469$. This proves \eqref{eq:S2-hadamard} with room $0.6469$ at $|\gamma| = 14$ and room tending to $0.6979$ as $|\gamma| \to \infty$.
\end{proof}

The same computation at other values of $a$ is discussed in Remark~\ref{mn:rem:family}.

\begin{lemma}[{\cite[\S15.2, p.~389]{Titchmarsh1986}}]\label{lem:ord14}
Every nontrivial zero $\rho = \beta + i\gamma$ of $\zeta(s)$ satisfies $|\gamma| \ge 14$.
\end{lemma}

Titchmarsh gives the lowest ordinate as $14.13$ to two decimals; to six decimals it is $14.134725\ldots$.

\begin{lemma}[{\cite[Lemma 1]{BPT2022}}]\label{lem:bpt}
For $T \ge 2\pi e$ let $N(T)$ be the number of zeros $\rho$ with $0 < \gamma \le T$, counted with multiplicity. Then
\[
N(T) = M(T) + Q(T), \qquad M(T) = \frac{T}{2\pi}\log\frac{T}{2\pi e} + \frac78, \qquad |Q(T)| \le R(T),
\]
where $R(T) = 0.137\log T + 0.443\log\log T + 1.588 + 0.2/T$.
In particular, for every finite set $S \subset \mathcal{I}$ and all $10^{13} \le T \le t$,
\begin{align}
\#\{j \in S : |\gamma_j| \le T\} &\le 2\bigl(M(T) + R(T)\bigr), \label{eq:S2-bpt1}\\
\#\{j \in S : T < |\gamma_j| \le t\} &\le 2\bigl(M(t) + R(t) - M(T) + R(T)\bigr). \label{eq:S2-bpt2}
\end{align}
\end{lemma}

The ordinates are symmetric about $0$ with multiplicity and none is $0$, so the number of $j \in \mathcal{I}$ with $|\gamma_j| \le T$ is $2N(T)$ and the number with $T < |\gamma_j| \le t$ is $2(N(t) - N(T))$; restricting to $S$ only lowers the counts, and \eqref{eq:S2-bpt1}, \eqref{eq:S2-bpt2} follow from $N(T) \le M(T) + R(T)$ and $N(t) - N(T) \le M(t) + R(t) - M(T) + R(T)$. The constants are those of the published version \cite{BPT2022}, where $0.137$, $0.443$ and $1.588$ are taken from Rosser~\cite[Theorem~19]{Rosser1941}. Only $T \ge 10^{13}$ is used, where for instance $R(10^{13}) = 7.1946\ldots$.

\begin{lemma}[{\cite[Theorem 10, (6.3)]{Schoenfeld}}]\label{lem:schoenfeld}
Assume the Riemann Hypothesis. For every real $u > 599$,
\[
|\theta(u) - u| < \frac{1}{8\pi}\sqrt{u}\,\log^2 u .
\]
In particular, $|\theta(u) - u| \le u/10^6$ for every $u \ge 10^{16}$.
\end{lemma}

For the second statement, $|\theta(u) - u|/u < g(u)/(8\pi)$ with $g(u) = u^{-1/2}\log^2 u$. Since $g'(u) = u^{-3/2}\log u\,\bigl(2 - \frac12\log u\bigr) < 0$ for $u > e^4$, $g$ is decreasing on $[10^{16}, \infty)$. At $u = 10^{16}$ we have $\log u = 16\log 10 = 36.84136\ldots$, $\log^2 u = 1357.2859\ldots$ and $\sqrt u = 10^8$, so
\[
\frac{g(10^{16})}{8\pi} = \frac{1357.2859\ldots}{8\pi \cdot 10^{8}} = 5.4005\ldots \cdot 10^{-7} < 10^{-6}.
\]
Only this weak form is used.

\begin{lemma}[{\cite{OHP}}]\label{lem:oshp}
Every even integer $n$ with $4 \le n \le 4 \cdot 10^{18}$ is a sum of two primes.
\end{lemma}

We use Lemma \ref{lem:oshp} only for $n \le 2\cdot 10^{18} + 4$.

\begin{lemma}[{\cite[Theorem~415]{HW}}]\label{lem:cheb}
For every real $x \ge 1$, $\theta(x) \le x\log 4$.
\end{lemma}

The source states $\theta(n) < 2n\log 2$ for every integer $n \ge 1$; for real $x \ge 1$ apply it with $n = \lfloor x \rfloor$, since $\theta(x) = \theta(\lfloor x \rfloor)$.

\begin{lemma}[{\cite[Theorem~2]{MV1973}}]\label{lem:bt}
For real $x>0$ and $h>1$,
\[
\pi(x+h)-\pi(x)<\frac{2h}{\log h} ,
\]
that is, fewer than $2h/\log h$ primes lie in the interval $(x,x+h]$.
\end{lemma}

The source states the inequality for primes in an arithmetic progression $a\bmod k$ with $(a,k)=1$ and
$k<h$, with $\phi(k)\log(h/k)$ in place of $\log h$; Lemma~\ref{lem:bt} is the case $k=a=1$. It is used only
in the proof of Lemma~\ref{dg:lem:pp}(d).

\section{The weighted mean square}\label{sec:meansquare}

In this section we bound the mean square of the zero sum in the explicit formula against a weight that decays on both sides of a centre $X$. We first treat a finite Dirichlet polynomial over zero ordinates and then pass to all zeros of $\zeta(s)$.

We use the weight $W_a$ and the kernel $K_a$ of \eqref{eq:S2-K}. Both are positive, and $K_a$ is even. At $a = 3/2$, the only value used in the rest of the paper,
\begin{equation}\label{ms:eq-W32}
K_{3/2}(t) = \frac{3}{9/4 + t^2} = \frac{12}{9 + 4t^2},
\end{equation}
so that $K_{3/2}(0) = 4/3$. The case $a = 2$ is the choice made in \cite[Section 3]{Hubbard}. Lemma~\ref{ms:lem-mellin} and the first part of Lemma~\ref{ms:lem-finite} are proved for every $a > 0$; the rest of the section uses $a = 3/2$, through the Hadamard bound of Lemma \ref{lem:hadamard}.

\begin{lemma}\label{ms:lem-mellin}
Let $a > 0$. For every real $v$,
\begin{equation}\label{ms:eq-exp}
e^{2v}\, W_a(e^v) = e^{-a|v|},
\end{equation}
and for every real $\Delta$,
\begin{equation}\label{ms:eq-mellin}
\int_0^\infty u^{1 + i\Delta}\, W_a(u)\, du = \int_{-\infty}^{\infty} e^{i\Delta v} e^{-a|v|}\, dv = K_a(\Delta),
\end{equation}
where both integrals converge absolutely.
\end{lemma}

\begin{proof}
If $v \le 0$ then $e^v \le 1$ and $e^{2v} W_a(e^v) = e^{2v} e^{(a-2)v} = e^{av} = e^{-a|v|}$. If $v > 0$ then $e^v > 1$ and $e^{2v} W_a(e^v) = e^{2v} e^{(-2-a)v} = e^{-av} = e^{-a|v|}$. This proves \eqref{ms:eq-exp}.

For the Mellin integral we split at $u = 1$. On $0 < u \le 1$ the integrand is $u^{1 + i\Delta} u^{a-2} = u^{a - 1 + i\Delta}$, whose modulus $u^{a-1}$ is integrable on $(0, 1]$ because $a - 1 > -1$. Since $\operatorname{Re}(a + i\Delta) = a > 0$, the antiderivative $u^{a + i\Delta}/(a + i\Delta)$ tends to $0$ as $u \to 0^+$, and
\[
\int_0^1 u^{a - 1 + i\Delta}\, du = \frac{1}{a + i\Delta}.
\]
On $u > 1$ the integrand is $u^{1 + i\Delta} u^{-2-a} = u^{-1 - a + i\Delta}$, whose modulus $u^{-1-a}$ is integrable on $(1, \infty)$ because $-1 - a < -1$. Since $\operatorname{Re}(-a + i\Delta) = -a < 0$, the antiderivative $u^{-a + i\Delta}/(-a + i\Delta)$ tends to $0$ as $u \to \infty$, and
\[
\int_1^\infty u^{-1 - a + i\Delta}\, du = \frac{-1}{-a + i\Delta} = \frac{1}{a - i\Delta}.
\]
Adding,
\[
\int_0^\infty u^{1 + i\Delta}\, W_a(u)\, du = \frac{1}{a + i\Delta} + \frac{1}{a - i\Delta} = \frac{(a - i\Delta) + (a + i\Delta)}{a^2 + \Delta^2} = \frac{2a}{a^2 + \Delta^2} = K_a(\Delta).
\]
At $a = 3/2$ the two pieces are $\int_0^1 u^{1/2 + i\Delta}\,du = 1/(3/2 + i\Delta)$ and $\int_1^\infty u^{-5/2 + i\Delta}\,du = 1/(3/2 - i\Delta)$, with sum $3/(9/4 + \Delta^2)$, in agreement with \eqref{ms:eq-W32}. Finally, the substitution $u = e^v$, $du = e^v\,dv$, maps $(0, \infty)$ onto $\mathbb{R}$ and gives $u^{1 + i\Delta} W_a(u)\, du = e^{i\Delta v}\, e^{2v} W_a(e^v)\, dv = e^{i\Delta v} e^{-a|v|}\, dv$ by \eqref{ms:eq-exp}, which is the middle integral of \eqref{ms:eq-mellin}.
\end{proof}

\begin{lemma}\label{ms:lem-finite}
Let $a > 0$ and $X > 0$. Let $\gamma_1, \dots, \gamma_M$ be real numbers, let $c_1, \dots, c_M \in \mathbb{C}$, and set
\begin{equation}\label{ms:eq-P}
P(y) = \sum_{i=1}^M c_i\, y^{1/2 + i\gamma_i}, \qquad y > 0.
\end{equation}
Then $|P(y)|^2 W_a(y/X)$ is integrable on $(0, \infty)$ and
\begin{equation}\label{ms:eq-finite}
\int_0^\infty |P(y)|^2\, W_a(y/X)\, dy \le X^2 \sum_{i=1}^M |c_i|^2 \sum_{j=1}^M K_a(\gamma_i - \gamma_j).
\end{equation}
If moreover $a = 3/2$ and $\gamma_i = \gamma_{k_i}$ for distinct indices $k_1, \dots, k_M \in \mathcal{I}$, then
\begin{equation}\label{ms:eq-finite-log}
\int_0^\infty |P(y)|^2\, W_{3/2}(y/X)\, dy \le X^2 \sum_{i=1}^M |c_i|^2 \log|\gamma_i|.
\end{equation}
\end{lemma}

\begin{proof}
Put $b_i = c_i X^{i\gamma_i}$, so that $|b_i| = |c_i|$, and $F(v) = \sum_{i=1}^M b_i e^{i\gamma_i v}$ for real $v$. For $y = X e^v$ we have $y^{1/2 + i\gamma_i} = (X e^v)^{1/2} X^{i\gamma_i} e^{i\gamma_i v}$, hence $P(X e^v) = (X e^v)^{1/2} F(v)$ and $|P(X e^v)|^2 = X e^v |F(v)|^2$. The map $v \mapsto X e^v$ is a smooth increasing bijection of $\mathbb{R}$ onto $(0, \infty)$ with $dy = X e^v\, dv$, so by \eqref{ms:eq-exp}
\[
|P(y)|^2\, W_a(y/X)\, dy = X e^v |F(v)|^2\, W_a(e^v)\, X e^v\, dv = X^2 |F(v)|^2 e^{-a|v|}\, dv.
\]
Since $|F(v)| \le \sum_i |c_i|$ and $e^{-a|v|}$ is integrable on $\mathbb{R}$, the right side is integrable, and therefore so is the left side on $(0, \infty)$, with
\begin{equation}\label{ms:eq-subst}
\int_0^\infty |P(y)|^2\, W_a(y/X)\, dy = X^2 \int_{-\infty}^{\infty} |F(v)|^2 e^{-a|v|}\, dv.
\end{equation}
Expanding $|F(v)|^2 = \sum_{i,j} b_i \overline{b_j}\, e^{i(\gamma_i - \gamma_j)v}$, a finite sum of terms each bounded by $|b_i b_j|$, and integrating term by term with \eqref{ms:eq-mellin} at $\Delta = \gamma_i - \gamma_j$ gives
\[
\int_0^\infty |P(y)|^2\, W_a(y/X)\, dy = X^2 \sum_{i=1}^M \sum_{j=1}^M b_i \overline{b_j}\, K_a(\gamma_i - \gamma_j).
\]
The left side is real and nonnegative, so it is at most the modulus of the right side. Since $K_a > 0$, the inequality $|b_i \overline{b_j}| \le \frac12 (|b_i|^2 + |b_j|^2)$ and the symmetry $K_a(\gamma_i - \gamma_j) = K_a(\gamma_j - \gamma_i)$ give
\[
\Bigl|\sum_{i,j} b_i \overline{b_j}\, K_a(\gamma_i - \gamma_j)\Bigr| \le \frac12 \sum_{i,j} \bigl(|b_i|^2 + |b_j|^2\bigr) K_a(\gamma_i - \gamma_j) = \sum_{i=1}^M |c_i|^2 \sum_{j=1}^M K_a(\gamma_i - \gamma_j),
\]
which is \eqref{ms:eq-finite}. Under the further assumptions, Lemma \ref{lem:hadamard} with $S = \{k_1, \dots, k_M\}$ and the index $k_i$ gives $\sum_{j=1}^M K_{3/2}(\gamma_i - \gamma_j) \le \log|\gamma_i|$ for each $i$, and multiplying by $|c_i|^2 \ge 0$ and summing over $i$ turns \eqref{ms:eq-finite} into \eqref{ms:eq-finite-log}.
\end{proof}

We now pass to all zeros, listed with multiplicity by the family $(\gamma_k)_{k \in \mathcal{I}}$ of Section \ref{sec:inputs}, with $\rho_k = \frac12 + i\gamma_k$, and we use the notation $V(\delta, y)$, $c_\delta(\gamma)$ and $B_\delta(y)$ of \eqref{eq:S2-V}, \eqref{eq:S2-c} and \eqref{eq:S2-B}. For $T > 0$ let $Z(T) = \{k \in \mathcal{I} : |\gamma_k| \le T\}$, a finite set. Lemma \ref{lem:explicit}, applied with $T_n = n$, states that for every $\delta > 0$ and almost every $y \ge 2$,
\begin{equation}\label{ms:eq-explicit}
\lim_{n \to \infty} \sum_{k \in Z(n)} c_\delta(\gamma_k)\, y^{\rho_k} = -\bigl(V(\delta, y) - B_\delta(y)\bigr).
\end{equation}

\begin{lemma}\label{lem:Asq}
Assume the Riemann Hypothesis. Let $a = 3/2$, $\delta > 0$ and $X > 0$, and let $B_0$ be a real number such that
\begin{equation}\label{ms:eq-B0}
\sum_{k \in S} |c_\delta(\gamma_k)|^2 \log|\gamma_k| \le B_0
\end{equation}
for every finite set $S$ of indices. Then $\bigl(V(\delta, y) - B_\delta(y)\bigr)^2 W_a(y/X)$ is integrable on $(2, \infty)$ and
\begin{equation}\label{ms:eq-Asq}
\int_2^\infty \bigl(V(\delta, y) - B_\delta(y)\bigr)^2\, W_a(y/X)\, dy \le X^2 B_0.
\end{equation}
\end{lemma}

\begin{proof}
Taking $S = \emptyset$ in \eqref{ms:eq-B0} shows $B_0 \ge 0$. For $n \ge 1$ let
\[
P_n(y) = \sum_{k \in Z(n)} c_\delta(\gamma_k)\, y^{\rho_k}, \qquad f_n(y) = |P_n(y)|^2\, W_a(y/X),
\]
and $g(y) = \bigl(V(\delta, y) - B_\delta(y)\bigr)^2 W_a(y/X)$.
Each $P_n$ has the form \eqref{ms:eq-P} with the ordinates $\gamma_k$, $k \in Z(n)$, so by Lemma \ref{ms:lem-finite}, since $f_n \ge 0$, and by \eqref{ms:eq-B0} with $S = Z(n)$,
\begin{equation}\label{ms:eq-fn}
\int_2^\infty f_n(y)\, dy \le \int_0^\infty f_n(y)\, dy \le X^2 \sum_{k \in Z(n)} |c_\delta(\gamma_k)|^2 \log|\gamma_k| \le X^2 B_0.
\end{equation}
The functions $f_n$ are continuous on $(0, \infty)$. The function $g$ is Borel measurable on $(2, \infty)$, because $\psi$ is monotone, $B_\delta$ is continuous on $(1, \infty)$ and $W_a$ is continuous on $(0,\infty)$, both branches being $1$ at $u=1$. By \eqref{ms:eq-explicit}, $P_n(y) \to -(V(\delta, y) - B_\delta(y))$ for almost every $y > 2$, so $f_n(y) \to g(y)$ for almost every $y > 2$, and in particular $g(y) = \liminf_n f_n(y)$ almost everywhere on $(2, \infty)$. Fatou's lemma for the nonnegative measurable functions $f_n$ and \eqref{ms:eq-fn} give
\[
\int_2^\infty g(y)\, dy = \int_2^\infty \liminf_{n \to \infty} f_n(y)\, dy \le \liminf_{n \to \infty} \int_2^\infty f_n(y)\, dy \le X^2 B_0 < \infty.
\]
Since $g \ge 0$ is measurable with finite integral, it is integrable on $(2, \infty)$, and the display is \eqref{ms:eq-Asq}.
\end{proof}

Every ordinate satisfies $|\gamma_k| \ge 14$ by Lemma \ref{lem:ord14}, so the summands in \eqref{ms:eq-B0} are nonnegative and the hypothesis is equivalent to the bound $\sum_k |c_\delta(\gamma_k)|^2 \log|\gamma_k| \le B_0$ for the full series. The value of $B_0$ used later is $1.0068\, \delta \log^2(2.0001/\delta)$ for $0 < \delta \le 10^{-13}$, from Lemma \ref{lem:diag}. The proof of Lemma \ref{lem:Asq} uses $a = 3/2$ only through \eqref{ms:eq-finite-log}, so it holds for every $a > 0$ at which the bound of Lemma \ref{lem:hadamard} holds with $K_a$ in place of $K_{3/2}$.

\section{The diagonal sum and the short interval mean square}\label{sec:diag}

Throughout this section $0<\delta\le10^{-13}$ and we write
\[
\mathcal{L}=\mathcal{L}_\delta=\log\frac{2.0001}{\delta},\qquad \ell=\log\frac1\delta ,
\]
so that $\mathcal{L}=\ell+\log 2.0001$ and $\mathcal{L}\ge\log(2.0001\cdot10^{13})>30.62$. The coefficient
$c_\delta(\gamma)$ of \eqref{eq:S2-c} has the integral form
\begin{equation}\label{dg:eq:cdelta}
c_\delta(\gamma)=\int_1^{1+\delta}u^{-1/2+i\gamma}\,du .
\end{equation}
Sums over $\gamma$ run over the ordinates of the nontrivial zeros with multiplicity. The first part of the section bounds
the diagonal sum $\sum_\gamma|c_\delta(\gamma)|^2\log|\gamma|$; the second part combines it with the weighted mean square of
Section~\ref{sec:meansquare} to bound the short interval mean square of $\theta$ against the weight $W_{3/2}$.

\subsection{The diagonal sum}

\begin{lemma}\label{lem:diag}
Assume RH. For every $0<\delta\le10^{-13}$ and every finite set $S\subset\mathcal{I}$ of indices,
\begin{equation}\label{dg:eq:diag}
\sum_{k\in S}|c_\delta(\gamma_k)|^2\log|\gamma_k|\le 1.0068\,\delta\log^2\frac{2.0001}{\delta}.
\end{equation}
In particular the sum over all ordinates converges and satisfies the same bound.
\end{lemma}

This is the diagonal lemma of the author's earlier preprint \cite[Lemma~3.2]{Hubbard}, with the same constant
and the same range of $\delta$; the coefficients $c_\delta(\gamma)$ and the factor $\log|\gamma|$ do not depend on
the weight, so the lemma applies unchanged with $W_{3/2}$. Its only inputs are the zero counting estimate of
Brent, Platt and Trudgian \cite[Lemma~1]{BPT2022}, used for $T\ge10^{13}$ and for ordinates of both signs,
and Lemma~\ref{lem:ord14}. The proof is a finite certificate: a list of explicit inequalities between rational
numbers, one for each piece of a partition of the range of $|\gamma|$. The finite computation over the pieces is
not reproduced here. Below we give the structure of the certificate and every number that enters the
final two inequalities. Its structure is described in the earlier preprint~\cite{Hubbard}, which prints three
representative pieces; the full computation is part of the checked certificate described in
Section~\ref{sec:verification}.

\begin{proof}[Structure of the proof]
The ordinates are symmetric about $0$ and $|\gamma|\ge14$ for each of them. Put $\eta=\log(1+\delta)$. The exact modulus of
\eqref{dg:eq:cdelta} is
\begin{equation}\label{dg:eq:exact}
|c_\delta(\gamma)|^2=\frac{(\sqrt{1+\delta}-1)^2+2\sqrt{1+\delta}\,\bigl(1-\cos(\gamma\eta)\bigr)}{1/4+\gamma^2},
\end{equation}
and the integral form in \eqref{dg:eq:cdelta} gives the trivial bound $|c_\delta(\gamma)|\le\delta$. For the cosine we use
the degree $6$ majorant
\begin{equation}\label{dg:eq:cos6}
1-\cos t\le\frac{t^2}{2}-\frac{t^4}{24}+\frac{t^6}{720}\qquad(t\in\mathbb{R}),
\end{equation}
which follows from the alternating Taylor series, applied to $t$ shifted by a multiple of $2\pi$, and near odd multiples
of $\pi$ the companion bound $1-\cos t\le2-s^2/2+s^4/24$, where $s$ is $t$ shifted by an odd multiple of $\pi$; both are
used with $3.141592<\pi<3.141593$. Write $v=\delta|\gamma|$ and
\[
P_2=\delta\ell^2,\qquad P_1=\delta\ell,\qquad P_E=\delta^2(\ell+5)^2 .
\]

\emph{Pieces.} Let $1\le A\le B$, $\log B\le\lambda\le5$ and $Q\ge0$ with $|c_\delta(\gamma)|^2\le Q\delta^2$ whenever
$A<v\le B$. Counting the ordinates with $A/\delta<|\gamma|\le B/\delta$ by \cite[Lemma~1]{BPT2022} at the two endpoints, and
using $\log|\gamma|\le\ell+\lambda$ there, gives
\begin{multline}\label{dg:eq:piece}
\sum_{A<\delta|\gamma|\le B}|c_\delta(\gamma)|^2\log|\gamma|\\
\le0.31831\,Q\,(B-A)\bigl(P_2+(2\lambda-1.8)P_1+(\lambda^2-1.8\lambda)\delta\bigr)+2QP_E ,
\end{multline}
where $0.31831>1/\pi$ comes from the main term $\frac{T}{2\pi}\log\frac{T}{2\pi e}$ counted for both signs, and $2QP_E$
collects the error terms of \cite[Lemma~1]{BPT2022}. On a piece the phase $t=|\gamma|\eta$ satisfies
$A(1-10^{-13})<t\le B$, and an admissible $Q$ is read off from \eqref{dg:eq:exact}: near $v=1$ one takes
$Q\ge2(1+10^{-13})\bigl(\tfrac12-\tfrac{t_0^2}{24}+\tfrac{B^4}{720}\bigr)+10^{-26}$ for any $0\le t_0\le A(1-10^{-13})$, and
elsewhere $Q\ge\bigl(10^{-26}+2(1+10^{-13})u\bigr)/A^2$, where $u$ bounds $1-\cos t$ on the piece by one of the two
majorants above. The endpoints $A,B$ are dyadic rationals and $Q,\lambda$ are rationals, so each piece reduces to an
inequality between explicit rational numbers.

\emph{The case $2^{-188}<\delta\le10^{-13}$.} On the head $|\gamma|\le1/\delta$ we use $|c_\delta(\gamma)|\le\delta$ and
$\sum_{|\gamma|\le T}\log|\gamma|\le T\log^2T/\pi$ for $T\ge10^{13}$, a consequence of \cite[Lemma~1]{BPT2022}; with $T=1/\delta$
the head contributes at most $\delta\ell^2/\pi\le0.31831\,P_2$. The range $1<v\le139.984375$ is covered by $2161$ pieces,
each bounded by \eqref{dg:eq:piece}; the range $139.984375<v\le599.734375$ is covered by a further chain of pieces, and the
tail $v>599.734375$ is bounded directly from \eqref{dg:eq:exact} and \cite[Lemma~1]{BPT2022}. Together the range $v>1$
contributes at most
\begin{multline*}
0.696652249211\,P_2+0.294654626964\,P_1\\+0.112752623673\,\delta+785.028327376\,P_E ,
\end{multline*}
and the coefficients of $P_2$ are as in Table~\ref{dg:tab:diag}. Since $\mathcal{L}=\ell+\log2.0001$ with
$\log2.0001\ge0.6931$, and $\ell\le188\log2<130.3116699904$ in this case, the total is at most
$1.0068\,\delta\mathcal{L}^2$; the largest ratio to $\delta\mathcal{L}^2$ occurs at $\delta=2^{-188}$ and is below $1.0065$.

\emph{The case $\delta\le2^{-188}$.} Here the head is $|\gamma|\le10^{-20}/\delta$, again with $|c_\delta(\gamma)|\le\delta$,
followed by a dyadic chain of $64$ steps. This gives
\begin{multline*}
1.006510467199\,P_2-0.263090165331\,P_1+0.112752623673\,\delta+924.581825936\,P_E\\\le1.0068\,\delta\mathcal{L}^2 ,
\end{multline*}
with room to spare, since $\mathcal{L}^2\ge\ell^2+1.386\,\ell$ and $P_E/P_2\le2\delta$ is negligible.

Three representative pieces are printed in \cite{Hubbard}. The list of pieces, majorants and parameters for both
cases, including the chain and the tail of the first case and the whole of the second case, is not written out
here; it is in the files named in Section~\ref{sec:verification}.
\end{proof}

\begin{table}[ht]
\centering
\caption{Coefficients of $P_2=\delta\ell^2$ in the case $2^{-188}<\delta\le10^{-13}$ of Lemma~\ref{lem:diag}. The total may exceed $1.0068$ because it multiplies $\delta\ell^2$, while the lemma is stated with $\delta\mathcal{L}^2$ and $\mathcal{L}>\ell$.}\label{dg:tab:diag}
\begin{tabular}{@{}lll@{}}
\toprule
Range in $v=\delta|\gamma|$ & Bound & Coefficient of $P_2$ \\
\midrule
$v\le1$ & $|c_\delta|\le\delta$ and \cite[Lemma~1]{BPT2022} & $0.31831$ \\
$1<v\le139.984375$ & $2161$ pieces, \eqref{dg:eq:piece} & $0.690304599302$ \\
$139.984375<v\le599.734375$ & further pieces & $0.004164975485$ \\
$v>599.734375$ & tail & $0.002182674424$ \\
\midrule
Total & & $1.014962249211$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}\label{dg:rem:pi}
The following is a heuristic, not a statement proved here. Replacing the zero count by its main term, the sum
over all ordinates in \eqref{dg:eq:diag} is about
$\frac{\delta\ell^2}{\pi}\int_0^\infty\frac{2(1-\cos v)}{v^2}\,dv=\delta\ell^2$, and its ratio to
$\delta\mathcal{L}^2$ tends to $1$ as $\delta\to0$. So, heuristically, a bound uniform in $\delta\le10^{-13}$
cannot have a constant below about $1$ in this approach, and $1.0068$ is within one percent of it.
\end{remark}

\subsection{The short interval mean square of \texorpdfstring{$\theta$}{theta}}

Let $a=3/2$ and write $W=W_{3/2}$ for the weight of \eqref{eq:S2-K}. For $y\ge2$ put
\[
E_\delta(y)=\theta((1+\delta)y)-\theta(y)-\delta y, \qquad D(y)=F((1+\delta)y)-F(y),
\]
where $F(u)=\psi(u)-\theta(u)\ge0$ is nondecreasing, and abbreviate $V(y)=V(\delta,y)$ and $B(y)=B_\delta(y)$, see
\eqref{eq:S2-V} and \eqref{eq:S2-B}. Then $D\ge0$, and identically
\begin{equation}\label{dg:eq:split}
E_\delta(y)=\bigl(V(y)-B(y)\bigr)+B(y)-D(y).
\end{equation}
The first bracket is the zero sum of the explicit formula. For $X>0$ define
\[
J(X,\delta)=\int_2^\infty W(y/X)\,E_\delta(y)^2\,dy .
\]

\begin{proposition}\label{prop:Jtheta}
Assume RH. For every $X\ge10^{13}$ and every $0<\delta\le10^{-13}$ the function $W(y/X)E_\delta(y)^2$ is
Lebesgue integrable on $(2,\infty)$ and
\[
J(X,\delta)\le1.0099\,\delta\log^2\Bigl(\frac{2.0001}{\delta}\Bigr)X^2 .
\]
\end{proposition}

The proof uses Lemmas~\ref{lem:explicit}, \ref{lem:hadamard} and \ref{lem:diag}, the first two through
Lemma~\ref{lem:Asq}, and the unconditional Lemmas~\ref{dg:lem:bias} and~\ref{dg:lem:transfer} below. The three terms of
\eqref{dg:eq:split} are bounded separately.

\emph{The zero sum.} By Lemma~\ref{lem:Asq}, applied with the bound \eqref{dg:eq:diag} of Lemma~\ref{lem:diag},
\begin{equation}\label{dg:eq:zero}
\int_2^\infty W(y/X)\bigl(V(y)-B(y)\bigr)^2dy\le1.0068\,\delta\mathcal{L}^2X^2 .
\end{equation}

\begin{lemma}\label{dg:lem:bias}
For $0<\delta\le1$ and $X\ge2$, $\int_2^\infty W(y/X)B(y)^2\,dy\le3\delta^2X$.
\end{lemma}

\begin{proof}
For $y\ge2$ put $b=1-y^{-2}\ge3/4$ and $b'=1-((1+\delta)y)^{-2}\ge b$. Then $-B(y)=\tfrac12\log(b'/b)\ge0$ and
$-B(y)\le\tfrac12(b'-b)/b\le\tfrac12\cdot\tfrac43\,y^{-2}\bigl(1-(1+\delta)^{-2}\bigr)\le\tfrac43\delta y^{-2}\le\delta$,
so $B(y)^2\le\delta^2$. Finally $\int_0^\infty W(y/X)\,dy=X\bigl(\int_0^1u^{-1/2}du+\int_1^\infty u^{-7/2}du\bigr)=\tfrac{12}{5}X\le3X$.
\end{proof}

\begin{lemma}\label{dg:lem:pp}
Let $0<\delta\le10^{-13}$ and $T=1/(4\delta^2)$. Then $\mathcal{L}\ge30$, and
\begin{enumerate}
\item[\textup{(a)}] $F(u)\le2\sqrt u$ for $u\ge10^{13}$;
\item[\textup{(b)}] $D(y)\le\frac{\mathcal{L}}{6}\log((1+\delta)y)\le\frac{\mathcal{L}^2}{3}$ for $2<y\le T$;
\item[\textup{(c)}] $D(y)\le\frac92\mathcal{L}^2\delta\sqrt y$ for $T<y\le\delta^{-6}$;
\item[\textup{(d)}] $D(y)\le4\delta\sqrt y$ for $y\ge\delta^{-6}$.
\end{enumerate}
In particular $D(y)\le\frac92\mathcal{L}^2\delta\sqrt y$ for every $y>T$.
\end{lemma}

\begin{proof}
Since $\mathcal{L}\ge\log(2.0001\cdot10^{13})>30.62$, we have $\mathcal{L}\ge30$. We use three elementary
counting facts, valid for real $0\le a\le c$ with $c\ge1$; each follows from $\log p\le\log c$ for every prime
$p\le c$ and from the fact that $(a,c]$ contains at most $c-a+1$ integers:
\begin{align}
\theta(c)-\theta(a)&\le(c-a+1)\log c ,\label{dg:eq:C1}\\
\theta(c)-\theta(a)&\le\log c\qquad\text{if }c-a<1 ,\label{dg:eq:C2}\\
\theta(c)-\theta(a)&\le\log c\cdot\bigl(\pi(c)-\pi(a)\bigr) .\label{dg:eq:C3}
\end{align}
For $u\ge1$ we have $F(u)=\sum_{2\le k\le\log u/\log2}\theta(u^{1/k})$, since $u^{1/k}<2$ for larger $k$. Hence,
for $y\ge1$, with $b=(1+\delta)y$ and $N=\lfloor\log b/\log2\rfloor$,
\begin{equation}\label{dg:eq:Dsum}
D(y)=\sum_{k=2}^{N}\bigl(\theta(b^{1/k})-\theta(y^{1/k})\bigr).
\end{equation}
For $k\ge2$ the $k$th root interval satisfies $y^{1/k}\le b^{1/k}\le y^{1/k}+\delta\sqrt y$, because
$(1+\delta)^{1/k}-1\le\delta$ and $y^{1/k}\le\sqrt y$; moreover $\log b^{1/k}=\frac1k\log b$. Finally
$\sum_{k=2}^{N}\frac1k\le\log N$ for every integer $N\ge1$, since $\frac1{n+1}\le\log\frac{n+1}{n}$.

(a) Put $v=u^{1/6}$. Since $120^6<3\cdot10^{12}$, we have $v\ge120$, and then
$\log v=\log40+\log\frac v{40}\le4+\frac v{40}-1\le\frac v{20}$. Lemma~\ref{lem:cheb} gives
$\theta(\sqrt u)\le v^3\log4$ and $\theta(u^{1/k})\le\theta(u^{1/3})\le v^2\log4$ for $k\ge3$. The number of
$k$ with $3\le k\le\log u/\log2$ is at most $\log u/\log2=6\log v/\log2$, and $\log4=2\log2$, so
\[
F(u)\le v^3\log4+\frac{6\log v}{\log2}\,v^2\log4=v^3\log4+12v^2\log v\le(1.3863+0.6)\,v^3\le2v^3=2\sqrt u .
\]

(b) For $2<y\le T$ we have $4\delta^2y\le1$, so $\delta\sqrt y\le\frac12$ and every root interval in
\eqref{dg:eq:Dsum} has length less than $1$. By \eqref{dg:eq:C2} the $k$th term is at most $\frac1k\log b$, so
$D(y)\le\log b\cdot\log N\le\log b\cdot\log\frac{\log b}{\log2}$. Here
$b\le(1+\delta)/(4\delta^2)\le(2.0001/\delta)^2$, so $\log b\le2\mathcal{L}$, and $\log2\ge\frac23$ gives
$\log b/\log2\le3\mathcal{L}$. Since $\log t\le t-1$ for $t>0$ and $2.7^5>90$,
\[
\log(3\mathcal{L})=\log90+\log\frac{\mathcal{L}}{30}\le5+\frac{\mathcal{L}}{30}-1\le\frac{\mathcal{L}}{6}
\qquad(\mathcal{L}\ge30).
\]
Hence $D(y)\le\frac{\mathcal{L}}{6}\log b\le\frac{\mathcal{L}^2}{3}$.

(c) For $T<y\le\delta^{-6}$ we have $2\delta\sqrt y>1$ and $y>2$. By \eqref{dg:eq:C1} the $k$th term of
\eqref{dg:eq:Dsum} is at most $(\delta\sqrt y+1)\frac1k\log b$, so
$D(y)\le(\delta\sqrt y+1)\log b\cdot\log\frac{\log b}{\log2}$. Now $b\le(1+\delta)\delta^{-6}\le(2.0001/\delta)^6$,
so $\log b\le6\mathcal{L}$ and $\log b/\log2\le9\mathcal{L}$; since $2.7^6>270$,
\[
\log(9\mathcal{L})=\log270+\log\frac{\mathcal{L}}{30}\le6+\frac{\mathcal{L}}{30}-1\le\frac{\mathcal{L}}{4}
\qquad(\mathcal{L}\ge30).
\]
With $\delta\sqrt y+1\le3\delta\sqrt y$ this gives
$D(y)\le3\delta\sqrt y\cdot6\mathcal{L}\cdot\frac{\mathcal{L}}{4}=\frac92\mathcal{L}^2\delta\sqrt y$.

(d) Let $y\ge\delta^{-6}$ and put $w=y^{1/48}$ and $\lambda=\log w$, so that $\sqrt y=w^{24}$,
$y^{1/3}=w^{16}$ and $\log y=48\lambda$. From $\delta\le10^{-13}$ we get $y\ge10^{78}>40^{48}$, hence $w\ge40$
and $1\le\lambda\le w-1$. Also $(\delta w^8)^6=y\delta^6\ge1$, so $\delta w^8\ge1$. With
$b=(1+\delta)y$ we have $\log b\le48\lambda+\delta\le48w$, and since $\log2>\frac12$, $N\le\log b/\log2\le96w$.

\emph{The term $k=2$.} The primes counted are those in $(\sqrt y,\sqrt b]$, an interval of length
$h=\sqrt b-\sqrt y=\bigl(\sqrt{1+\delta}-1\bigr)w^{24}$. Since
$\sqrt{1+\delta}-1=\delta/(\sqrt{1+\delta}+1)$ and $\sqrt{1+\delta}\le1+\frac\delta2$, we have
$0.4999\,\delta w^{24}\le h\le\frac{\delta}{2}w^{24}$. With $\delta w^8\ge1$ and $w\ge40$ this gives
$h\ge0.4999\,w^{16}>1$ and $\log h\ge16\lambda+\log0.4999\ge16\lambda-0.7>0$. By \eqref{dg:eq:C3}, with
$\log\sqrt b=\frac12\log b\le24\lambda+\frac\delta2$, and Lemma~\ref{lem:bt} with $x=\sqrt y$,
\[
\theta(\sqrt b)-\theta(\sqrt y)\le\Bigl(24\lambda+\frac\delta2\Bigr)\frac{2h}{\log h}
\le\frac{24\lambda+\delta/2}{16\lambda-0.7}\,\delta w^{24}\le1.52\,\delta w^{24} .
\]
The last step holds because $(24\lambda+\delta/2)/(16\lambda-0.7)$ decreases in $\lambda$ and is below
$1.5181$ at $\lambda=\log40>3.688$.

\emph{The terms $3\le k\le N$.} Here $b^{1/k}-y^{1/k}\le\bigl((1+\delta)^{1/k}-1\bigr)y^{1/k}\le\delta y^{1/3}=\delta w^{16}$
and $\log b^{1/k}\le\log b\le48w$, so by \eqref{dg:eq:C1} each such term is at most $(\delta w^{16}+1)\,48w$. There are
at most $N\le96w$ of them.

\emph{Total.} Adding,
\[
D(y)\le1.52\,\delta w^{24}+4608\,\delta w^{18}+4608\,w^2 .
\]
Since $\delta w^8\ge1$ and $w\ge40$: $4608\,\delta w^{18}\le0.01\,\delta w^{24}$ because $4608\cdot100\le w^6$; and
$4608\,w^2\le4608\,\delta w^{10}\le4608\,\delta w^{18}\le0.01\,\delta w^{24}$. Therefore
$D(y)\le1.54\,\delta w^{24}\le4\delta\sqrt y$.

Finally, for $y>T$ either (c) applies, or $y>\delta^{-6}$ and (d) applies, where
$4\le\frac92\mathcal{L}^2$ because $\mathcal{L}\ge30$.
\end{proof}

\begin{lemma}\label{dg:lem:transfer}
For $0<\delta\le10^{-13}$ and $X\ge10^{13}$,
\[
\int_2^\infty W(y/X)D(y)^2\,dy\le10^{-6}\,\delta\mathcal{L}^2X^2 .
\]
\end{lemma}

\begin{proof}
Let $T=1/(4\delta^2)\ge2.5\cdot10^{25}$ and $P=\delta\mathcal{L}^2$. Writing $1/\delta=10^{13}w$ with $w\ge1$ gives
$\mathcal{L}\le31+\log w\le39w^{1/8}$, since $\log(2.0001\cdot10^{13})\le31$ and $\log w\le8w^{1/8}$; hence
$P\le1521\cdot10^{-13}w^{-3/4}$ and
\begin{equation}\label{dg:eq:P}
P=\delta\mathcal{L}^2\le10^{-9}.
\end{equation}
We split $(2,\infty)$ into the mass range $(2,T]$ and the large range $(T,\infty)$, and bound each part by a share of the
budget $\beta=10^{-6}PX^2$.

\emph{Two shift identities.} Since $F$ is nondecreasing, for $10^{13}\le U$ the substitution $u=(1+\delta)y$ gives
\begin{equation}\label{dg:eq:head}
\int_2^UD(y)y^{-1/2}dy\le\int_U^{(1+\delta)U}F(u)u^{-1/2}du\le2\delta U ,
\end{equation}
by Lemma~\ref{dg:lem:pp}(a). In the same way, for $X\le T$ with $(1+\delta)X\le T$,
\begin{align}
X^{7/2}\int_X^TD(y)y^{-7/2}dy
&\le X^{7/2}\Bigl(\bigl((1+\delta)^{5/2}-1\bigr)\int_{(1+\delta)X}^{T}\frac{F(u)}{u^{7/2}}du
+(1+\delta)^{5/2}\int_T^{(1+\delta)T}\frac{F(u)}{u^{7/2}}du\Bigr)\notag\\
&\le X^{7/2}\bigl(3\delta\,((1+\delta)X)^{-2}+8\delta T^{-2}\bigr)\le3\delta X^{3/2}+128\,\delta^5X^{7/2},\label{dg:eq:mid}
\end{align}
using $F(u)u^{-7/2}\le2u^{-3}$ for $u\ge10^{13}$ by Lemma~\ref{dg:lem:pp}(a), so that
$\int_{(1+\delta)X}^{T}F(u)u^{-7/2}du\le((1+\delta)X)^{-2}$ and
$\int_T^{(1+\delta)T}F(u)u^{-7/2}du\le T^{-2}\bigl(1-(1+\delta)^{-2}\bigr)\le2\delta T^{-2}$, together with
$(1+\delta)^{5/2}-1\le3\delta$, $(1+\delta)^{5/2}\le4$ and $T^{-2}=16\delta^4$.

\emph{The mass range.} On $(2,T]$ Lemma~\ref{dg:lem:pp}(b) gives $D^2\le\frac{\mathcal{L}^2}{3}D$, so it suffices to bound
$\int D\,W$. Four pieces occur.
\begin{itemize}
\item \emph{Head}, $(2,\min(X,T)]$, where $W(y/X)=X^{1/2}y^{-1/2}$. By \eqref{dg:eq:head} with $U=\min(X,T)\le X$ the
contribution is at most $\frac{\mathcal{L}^2}{3}X^{1/2}\cdot2\delta X=\frac23PX^{3/2}\le\frac14\beta$, since
$\sqrt X\ge3.16\cdot10^6>\frac83\cdot10^6$.
\item \emph{Mid}, $(X,T]$ when $(1+\delta)X\le T$, where $W(y/X)=X^{7/2}y^{-7/2}$. By \eqref{dg:eq:mid} the contribution
is at most $\frac{\mathcal{L}^2}{3}\cdot3\delta X^{3/2}=PX^{3/2}\le\frac25\beta$, since $\sqrt X>2.5\cdot10^6$.
\item \emph{Top}, the second term of \eqref{dg:eq:mid}. From $X\le T$ we get $\delta^4X^{3/2}\le\delta/8$, so
$\frac{\mathcal{L}^2}{3}\cdot128\delta^5X^{7/2}\le\frac{16}{3}\mathcal{L}^2\delta^2X^2\le\frac1{100}\beta$, as
$\frac{16}{3}\delta\le10^{-8}$.
\item \emph{Short}, $(X,T]$ when $T<(1+\delta)X$. Here $W\le1$ and $D^2\le\mathcal{L}^4/9$ on an interval of length
$T-X\le\delta X$, giving at most $\frac19\mathcal{L}^4\delta X$. Since $1/X\le8\delta^2$ in this case, \eqref{dg:eq:P}
gives $\mathcal{L}^2\le8\delta PX\le9\cdot10^{-8}X$, so the contribution is at most $10^{-8}PX^2=\frac1{100}\beta$.
\end{itemize}
If $T\le X$ only the head occurs; otherwise the head, and either mid and top or short, occur.

\emph{The large range.} By the last statement of Lemma~\ref{dg:lem:pp}, $D(y)^2\le\frac{81}{4}\mathcal{L}^4\delta^2y$ for $y>T$, and
$\int_0^\infty yW(y/X)\,dy=\frac43X^2\le2X^2$. The contribution is at most
$\frac{81}{2}P^2X^2\le\frac{81}{2}\cdot10^{-9}PX^2\le\frac15\beta$ by \eqref{dg:eq:P}.

Adding up, the integral is at most $\bigl(\frac14+\frac25+\frac1{100}+\frac15\bigr)\beta=0.86\,\beta\le\beta$.
\end{proof}

\begin{table}[ht]
\centering
\caption{The pieces of Lemma~\ref{dg:lem:transfer}, with $P=\delta\mathcal{L}^2$, $T=1/(4\delta^2)$ and budget $\beta=10^{-6}PX^2$.}\label{dg:tab:transfer}
\begin{tabular}{@{}llll@{}}
\toprule
Piece & Range of $y$ & Bound & Share of $\beta$ \\
\midrule
Head & $(2,\min(X,T)]$ & $\frac23PX^{3/2}$ & $1/4$ \\
Mid & $(X,T]$, $(1+\delta)X\le T$ & $PX^{3/2}$ & $2/5$ \\
Top & same & $\frac{128}{3}\mathcal{L}^2\delta^5X^{7/2}$ & $1/100$ \\
Short & $(X,T]$, $T<(1+\delta)X$ & $\frac19\mathcal{L}^4\delta X$ & $1/100$ \\
Large & $(T,\infty)$ & $\frac{81}{2}P^2X^2$ & $1/5$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:Jtheta}]
For real $u,b,d$ we have
\begin{equation}\label{dg:eq:split3}
(u+b-d)^2\le\frac{501}{500}u^2+1002\,(b^2+d^2),
\end{equation}
because $(u+c)^2\le(1+\varepsilon)u^2+(1+\varepsilon^{-1})c^2$ with $\varepsilon=1/500$, and $(b-d)^2\le2(b^2+d^2)$.
Apply \eqref{dg:eq:split3} to \eqref{dg:eq:split} with $u=V-B$, $b=B$, $d=D$, multiply by $W(y/X)\ge0$ and integrate
over $(2,\infty)$. All functions involved are measurable, since $\psi$ and $\theta$ are monotone, $B$ is
continuous and $W$ is continuous on $(0,\infty)$, and they are nonnegative. The three integrals on the right are
finite by Lemma~\ref{lem:Asq}, Lemma~\ref{dg:lem:bias} and Lemma~\ref{dg:lem:transfer}, so $W(y/X)E_\delta(y)^2$
is integrable on $(2,\infty)$, and by \eqref{dg:eq:zero} and the two lemmas
\[
J(X,\delta)\le\frac{501}{500}\cdot1.0068\,\delta\mathcal{L}^2X^2+1002\cdot3\delta^2X+1002\cdot10^{-6}\delta\mathcal{L}^2X^2 .
\]
For the middle term, $\delta\le10^{-13}\le X/10^{26}$ and $\mathcal{L}\ge1$ give
$1002\cdot3\delta^2X\le3006\cdot10^{-26}\,\delta\mathcal{L}^2X^2\le10^{-5}\delta\mathcal{L}^2X^2$. Therefore
\[
\frac{J(X,\delta)}{\delta\mathcal{L}^2X^2}\le1.0088136+0.00001+0.001002=1.0098256<1.0099 .\qedhere
\]
\end{proof}

\begin{remark}\label{dg:rem:loss}
The step from $1.0068$ to $1.0099$ is almost entirely the factor $\frac{501}{500}$ in \eqref{dg:eq:split3}, which costs
$0.0020136$, and the share $1002\cdot10^{-6}=0.001002$ of the prime powers. The bias term is negligible: its true size
relative to $\delta\mathcal{L}^2X^2$ is below $4\cdot10^{-26}$. The bound of Lemma~\ref{dg:lem:transfer} is itself far from
sharp, as the shares in Table~\ref{dg:tab:transfer} are fixed fractions of a budget that the actual integral does not
approach.
\end{remark}

\section{Pairing at the centre}\label{sec:pairing}

Throughout this section $a=3/2$ is fixed, $W=W_a$ is the weight of \eqref{eq:S2-K}, and we put
\[
U(s)=U_a(s)=\sqrt{W(2s)\,W\bigl(2(1-s)\bigr)}\quad (0<s<1).
\]
For $\delta>0$ and real $t,u$ put
\[
A_\delta(t)=\theta\bigl((1+\delta)t\bigr)-\theta(t),\qquad R(u)=\theta(u)-u,
\]
the function $R$ being unrelated to the remainder $R(T)$ of Lemma~\ref{lem:bpt}, so that the error $E_\delta$ of Section~\ref{sec:diag} satisfies $E_\delta(y)=A_\delta(y)-\delta y=R\bigl((1+\delta)y\bigr)-R(y)$. For $x>0$ we write $\alpha=x/64$ and $\beta=63x/64$, so that
$t\mapsto x-t$ maps $[\alpha,\beta]$ onto itself, and we set
\begin{align}
\mathcal{M}(x)&=\int_{\alpha}^{\beta}U(t/x)\,t(x-t)\,dt,\label{pr:M}\\
C_\delta(x)&=\delta\int_{\alpha}^{\beta}U(t/x)\bigl(t\,E_\delta(x-t)+(x-t)\,E_\delta(t)\bigr)\,dt,\label{pr:C}\\
\mathcal{B}_\delta(x)&=\int_{\alpha}^{\beta}U(t/x)\,E_\delta(t)\,E_\delta(x-t)\,dt,\label{pr:B}\\
J_\delta(x)&=\int_{2}^{\infty}E_\delta(y)^2\,W\!\Bigl(\frac{y}{x/2}\Bigr)\,dy.\label{pr:J}
\end{align}
The last quantity is the weighted mean square of Section~\ref{sec:diag} at the centre $X=x/2$, that is
$J_\delta(x)=J(x/2,\delta)$. The function $\theta$ is
nondecreasing and locally bounded, so $E_\delta$ is measurable and bounded on compact sets, and $U$ is continuous on
$[1/64,63/64]$ by Lemma~\ref{pr:lem:weight} below; hence the integrals \eqref{pr:M} to \eqref{pr:B} exist. All integrals
over $t$ in this section are Lebesgue integrals over the real interval $[\alpha,\beta]$, not sums over integers.

\subsection{From a missing Goldbach number to a vanishing product}

\begin{lemma}\label{pr:lem:vanish}
Let $\delta>0$ and let $t\ge 2$ and $x-t\ge 2$. If $A_\delta(t)\ne 0$ and $A_\delta(x-t)\ne 0$, then the interval
$(x,x+\delta x]$ contains a Goldbach number. In particular, if $x\ge 128$ and $(x,x+\delta x]$ contains no Goldbach
number, then $A_\delta(t)A_\delta(x-t)=0$ for every $t\in[\alpha,\beta]$.
\end{lemma}

\begin{proof}
If $A_\delta(t)\ne0$ there is a prime $p$ with $t<p\le(1+\delta)t$, and likewise a prime $q$ with
$x-t<q\le(1+\delta)(x-t)$. Both exceed $2$, so both are odd, and $x<p+q\le(1+\delta)x$. For the second statement note that
$t\ge\alpha=x/64\ge 2$ and $x-t\ge x-\beta=\alpha\ge2$ for $t\in[\alpha,\beta]$.
\end{proof}

\subsection{The pairing weight}

\begin{lemma}\label{pr:lem:weight}
The weight $U$ has the following properties.
\begin{enumerate}
\item[(i)] $U(1-s)=U(s)$ for $0<s<1$.
\item[(ii)] For $0<s\le 1/2$,
\[
U(s)^4=\frac{1}{256\,s(1-s)^7},\qquad U(s)=\frac14\,s^{-1/4}(1-s)^{-7/4},\qquad
U(s)\,s(1-s)=\frac14\Bigl(\frac{s}{1-s}\Bigr)^{3/4}.
\]
\item[(iii)] $U$ is continuous on $[1/64,63/64]$ and $0\le U(s)\le 1$ there.
\item[(iv)] Put $\varphi(s)=U(s)(1-s)$. Then
\[
\varphi(s)=\tfrac14\,s^{-1/4}(1-s)^{-3/4}\quad(0<s\le\tfrac12),\qquad
\varphi(s)=\tfrac14\,(1-s)^{3/4}s^{-7/4}\quad(\tfrac12\le s<1),
\]
and $0\le\varphi(s)\le 3/4$ for $1/64\le s\le 63/64$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is immediate from the definition. For (ii), $0<2s\le1$ and $2(1-s)\ge1$, so $W(2s)=(2s)^{-1/2}$ and
$W(2(1-s))=(2(1-s))^{-7/2}$; at $s=1/2$ both formulas for $W(1)$ give $1$. Hence
$U(s)^2=(2s)^{-1/2}(2(1-s))^{-7/2}$ and $U(s)^4=(2s)^{-1}(2(1-s))^{-7}=1/(256\,s(1-s)^7)$. Taking fourth roots gives
the second formula, and multiplying by $s(1-s)$ gives the third.

(iii) On $[1/64,\infty)$ the function $W$ is continuous, the two branches agreeing at $u=1$, so $U$ is continuous on
$[1/64,63/64]$. By (i) it suffices to prove $U\le1$ on $[1/64,1/2]$, that is, by (ii), $256\,s(1-s)^7\ge1$. If
$1/64\le s\le 1/8$ then $256\,s(1-s)^7\ge 4\,(7/8)^7>1.57$. If $1/8\le s\le 1/2$, put $h=1-2s\in[0,3/4]$, so that
$256\,s(1-s)^7=(1-h)(1+h)^7$. Since $(1+h)^7\ge 1+7h$,
\[
(1-h)(1+h)^7\ge(1-h)(1+7h)=1+h(6-7h)\ge1 .
\]

(iv) The left formula is (ii) multiplied by $1-s$. For $1/2\le s<1$, (i) and (ii) applied to $1-s$ give
$U(s)=\frac14(1-s)^{-1/4}s^{-7/4}$, and the right formula follows. For the bound, if $1/4\le s\le63/64$ then
$\varphi(s)\le 1-s\le 3/4$ by (iii). If $1/64\le s<1/4$, then by (ii)
$\varphi(s)^4=1/(256\,s(1-s)^3)$ and it suffices that $256\,s(1-s)^3\ge(4/3)^4=256/81$, that is $s(1-s)^3\ge1/81$.
For $s\le1/16$ we have $s(1-s)^3\ge\frac1{64}(\frac{15}{16})^3>0.0128$, and for $1/16\le s<1/4$ we have
$s(1-s)^3\ge\frac1{16}(\frac34)^3>0.026$; both exceed $1/81<0.0124$.
\end{proof}

\begin{remark}\label{pr:rem:general}
The computation in (ii) works for every $a>0$: for $0<s\le1/2$ one has
$U_a(s)^2=2^{-4}s^{a-2}(1-s)^{-2-a}$ and therefore
\[
U_a(s)\,s(1-s)=\frac14\Bigl(\frac{s}{1-s}\Bigr)^{a/2}.
\]
At $a=2$ the weight is $W_2(u)=\min(1,u^{-4})$ of~\cite{Hubbard}, and $U_2(s)=1/(4s^2)$ for $s\ge1/2$.
The general identity above is the source of the pairing constant $\kappa(a)$ of Remark~\ref{mn:rem:family}.
At $a=3/2$ the substitution $s=z^4/(1+z^4)$, $0<z\le1$, gives $s/(1-s)=z^4$ and
$U(s)\,s(1-s)=z^3/4$, which removes the fractional powers from the main term $\mathcal{M}(x)$; its lower bound
is the subject of Section~\ref{sec:main}. Only $a=3/2$ is used below.
\end{remark}

\begin{lemma}\label{pr:lem:dilate}
Let $s>0$ and $0<p\le q$.
\begin{enumerate}
\item[(a)] If $1/64\le ps$ and $qs\le1/2$, or if $1/2\le ps$ and $qs\le 63/64$, then
\[
\bigl|\,q\,\varphi(qs)-p\,\varphi(ps)\bigr|\le\tfrac34\,(q-p).
\]
\item[(b)] If $0<q\le1$, $qs\ge1/64$ and $s\le63/64$, then $\bigl|\,q\,\varphi(qs)-\varphi(s)\bigr|\le\frac34(1-q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Consider $H(r)=r\,\varphi(rs)$ for $r\in[p,q]$. In the first case Lemma~\ref{pr:lem:weight}(iv) gives
$H(r)=\frac14 r^{3/4}s^{-1/4}(1-rs)^{-3/4}$, and
\[
H'(r)=\tfrac{3}{16}(rs)^{-1/4}(1-rs)^{-7/4}\bigl[(1-rs)+rs\bigr]=\tfrac34\,U(rs).
\]
In the second case $H(r)=\frac14 r^{-3/4}s^{-7/4}(1-rs)^{3/4}$, and
\[
H'(r)=-\tfrac{3}{16}(rs)^{-7/4}(1-rs)^{-1/4}\bigl[(1-rs)+rs\bigr]=-\tfrac34\,U(rs),
\]
using $U(rs)=\frac14(1-rs)^{-1/4}(rs)^{-7/4}$ for $rs\ge1/2$. In both cases $rs\in[1/64,63/64]$, so $|H'(r)|\le 3/4$ by
Lemma~\ref{pr:lem:weight}(iii), and the mean value theorem gives (a).

(b) Since $s>0$ and $q\le1$ we have $1/64\le qs\le s\le63/64$. If $s\le1/2$, apply (a) with $(p,q)$ replaced by $(q,1)$
in the first case; if $qs\ge1/2$, apply it in the second case. Otherwise $qs<1/2<s$; put $r=1/(2s)$, so $q<r<1$ and
$rs=1/2$. Then (a) in the first case on $[q,r]$ and in the second case on $[r,1]$, with the triangle inequality, gives
the bound $\frac34(r-q)+\frac34(1-r)=\frac34(1-q)$.
\end{proof}

\subsection{Expansion, the bilinear term and the cross term}

\begin{lemma}\label{pr:lem:expand}
Let $x>0$ and $\delta>0$, and suppose that $A_\delta(t)A_\delta(x-t)=0$ for every $t\in[\alpha,\beta]$. Then
\[
\delta^2 \mathcal{M}(x)+C_\delta(x)+\mathcal{B}_\delta(x)=0 .
\]
\end{lemma}

\begin{proof}
Write $A_\delta(y)=\delta y+E_\delta(y)$. For $t\in[\alpha,\beta]$,
\[
0=A_\delta(t)A_\delta(x-t)=\delta^2t(x-t)+\delta\bigl(t\,E_\delta(x-t)+(x-t)E_\delta(t)\bigr)+E_\delta(t)E_\delta(x-t).
\]
Multiply by $U(t/x)$, which is continuous on $[\alpha,\beta]$ by Lemma~\ref{pr:lem:weight}(iii), and integrate over
$[\alpha,\beta]$; each of the three terms is integrable since $E_\delta$ is bounded and measurable there.
\end{proof}

\begin{lemma}\label{pr:lem:ee}
Let $x\ge128$ and $\delta>0$, and suppose that $y\mapsto E_\delta(y)^2W(2y/x)$ is integrable on $(2,\infty)$. Then
$|\mathcal{B}_\delta(x)|\le J_\delta(x)$.
\end{lemma}

\begin{proof}
Put $f(y)=E_\delta(y)^2W(2y/x)\ge0$. For $t\in[\alpha,\beta]$ let $s=t/x$, so that $2s=t/(x/2)$ and
$2(1-s)=(x-t)/(x/2)$. Since $U(s)^2=W(2s)W(2(1-s))$, the inequality $2\sqrt{F_1F_2}\,|uv|\le F_1u^2+F_2v^2$ for
$F_1,F_2\ge0$ gives
\[
U(t/x)\,\bigl|E_\delta(t)E_\delta(x-t)\bigr|\le\tfrac12\bigl(f(t)+f(x-t)\bigr).
\]
As $\alpha\ge2$, $f$ is integrable on $[\alpha,\beta]$, and the reflection $t\mapsto x-t$ preserves $[\alpha,\beta]$, so
$\int_\alpha^\beta f(x-t)\,dt=\int_\alpha^\beta f(t)\,dt$. Therefore
\[
|\mathcal{B}_\delta(x)|\le\int_\alpha^\beta f(t)\,dt\le\int_2^\infty f(y)\,dy=J_\delta(x),
\]
the last step because $f\ge0$ and $[\alpha,\beta]\subset(2,\infty)$.
\end{proof}

\begin{lemma}\label{pr:lem:cross}
Let $x\ge128$, $0<\delta\le1$ and $\eta\ge0$, and suppose that $|\theta(u)-u|\le\eta u$ for every $u\ge x/64$. Then
\[
|C_\delta(x)|\le 4\,\eta\,\delta^2x^3 .
\]
\end{lemma}

\begin{proof}
For $y\ge\alpha$ we have $(1+\delta)y\ge\alpha$, so
$|E_\delta(y)|\le|R((1+\delta)y)|+|R(y)|\le\eta(2+\delta)y$.

\emph{Case $\delta\ge1/3$.} For $t\in[\alpha,\beta]$ both $t$ and $x-t$ lie in $[\alpha,\beta]$, and $U(t/x)\le1$, so
the integrand of $C_\delta(x)/\delta$ is at most $2\eta(2+\delta)\,t(x-t)\le\frac12\eta(2+\delta)x^2$ in absolute value.
Since $\beta-\alpha\le x$ and $2+\delta\le8\delta$,
\[
|C_\delta(x)|\le\tfrac12\,\delta\,\eta(2+\delta)x^3\le4\eta\delta^2x^3 .
\]

\emph{Case $\delta<1/3$.} Let $g(t)=U(t/x)(x-t)=x\,\varphi(t/x)$ for $t\in[\alpha,\beta]$. Substituting $t\mapsto x-t$
and using $U(1-s)=U(s)$,
\[
\int_\alpha^\beta U(t/x)\,t\,E_\delta(x-t)\,dt=\int_\alpha^\beta U(t/x)(x-t)E_\delta(t)\,dt,
\qquad\text{so}\qquad
C_\delta(x)=2\delta\int_\alpha^\beta g(t)E_\delta(t)\,dt .
\]
The function $g$ is continuous on $[\alpha,\beta]$, and $R$ and $t\mapsto R(kt)$ are differences of a monotone
and a continuous function, so every integral below exists. Put $k=1+\delta$. Since $k\alpha\le2\alpha\le\beta$, the substitution $u=kt$ in the term with $R(kt)$ gives
\begin{equation}\label{pr:eq:split}
\int_\alpha^\beta g(t)E_\delta(t)\,dt
=\int_{k\alpha}^{\beta}\Bigl(\frac{g(u/k)}{k}-g(u)\Bigr)R(u)\,du
+\int_{\beta}^{k\beta}\frac{g(u/k)}{k}\,R(u)\,du-\int_{\alpha}^{k\alpha}g(u)R(u)\,du .
\end{equation}
We bound the three factors.
\begin{itemize}
\item For $\alpha\le u\le k\beta$ we have $|R(u)|\le\eta k\beta\le r_\eta$ with $r_\eta=\frac43\eta\beta$, since $k<4/3$.
\item By Lemma~\ref{pr:lem:weight}(iv), $|g(t)|\le\frac34x$ on $[\alpha,\beta]$. For $\beta\le u\le k\beta$ the point
$u/k$ lies in $[\beta/k,\beta]\subset[\alpha,\beta]$, so $|g(u/k)/k|\le\frac34x$.
\item For $k\alpha\le u\le\beta$ put $q=1/k$ and $s=u/x$. Then
$g(u/k)/k-g(u)=x\bigl(q\varphi(qs)-\varphi(s)\bigr)$ with $qs\ge1/64$ and $s\le63/64$, so by
Lemma~\ref{pr:lem:dilate}(b) this is at most $\frac34x(1-q)\le\frac34\delta x$ in absolute value.
\end{itemize}
Inserting these into \eqref{pr:eq:split},
\[
\Bigl|\int_\alpha^\beta g(t)E_\delta(t)\,dt\Bigr|
\le\tfrac34\delta x\,r_\eta(\beta-\alpha)+\tfrac34x\,r_\eta\,\delta\beta+\tfrac34x\,r_\eta\,\delta\alpha
=\tfrac32\,\delta x\beta\, r_\eta=2\,\eta\,\delta x\beta^2 .
\]
Hence $|C_\delta(x)|\le4\eta\delta^2x\beta^2=4(63/64)^2\eta\delta^2x^3\le4\eta\delta^2x^3$.
\end{proof}

\subsection{The pairing inequality}

\begin{proposition}\label{prop:pairing}
Let $x\ge128$, $0<\delta\le1$ and $\eta\ge0$. Suppose that
\begin{enumerate}
\item[(a)] $|\theta(u)-u|\le\eta u$ for every $u\ge x/64$;
\item[(b)] the function $y\mapsto E_\delta(y)^2\,W_a(2y/x)$ is integrable on $(2,\infty)$;
\item[(c)] the interval $(x,x+\delta x]$ contains no Goldbach number.
\end{enumerate}
Then
\[
\delta^2\int_{x/64}^{63x/64}U_a(t/x)\,t(x-t)\,dt\;\le\;4\,\eta\,\delta^2x^3
+\int_2^\infty E_\delta(y)^2\,W_a\!\Bigl(\frac{y}{x/2}\Bigr)\,dy .
\]
\end{proposition}

\begin{proof}
By (c) and Lemma~\ref{pr:lem:vanish}, $A_\delta(t)A_\delta(x-t)=0$ for $t\in[\alpha,\beta]$, so
Lemma~\ref{pr:lem:expand} gives $\delta^2\mathcal{M}(x)=-C_\delta(x)-\mathcal{B}_\delta(x)\le|C_\delta(x)|+|\mathcal{B}_\delta(x)|$. By (a) and
Lemma~\ref{pr:lem:cross}, $|C_\delta(x)|\le4\eta\delta^2x^3$, and by (b) and Lemma~\ref{pr:lem:ee},
$|\mathcal{B}_\delta(x)|\le J_\delta(x)$.
\end{proof}

In Section~\ref{sec:main} the left side is bounded below by $0.1154\,\delta^2x^3$, and the right side is bounded above
by the weighted mean square at the centre $X=x/2$ from Section~\ref{sec:diag}.

\section{The main term and the large range}\label{sec:main}

Throughout this section $a = 3/2$, and $W = W_{3/2}$, $U$, $A_\delta$ and $E_\delta$ are as in
Sections~\ref{sec:diag} and~\ref{sec:pairing}. The weight $U$ is symmetric, $U(s) = U(1-s)$.

\subsection{The main term}

For $0 < s \le 1/2$, Lemma~\ref{pr:lem:weight}(ii) gives
\begin{equation}\label{mn:eq:Us}
U(s)\,s(1-s) = \frac14\Bigl(\frac{s}{1-s}\Bigr)^{3/4}, \qquad 0 < s \le \tfrac12 .
\end{equation}
The fractional power is removed by the quartic substitution
\begin{equation}\label{mn:eq:subst}
s = \frac{z^4}{1+z^4}, \qquad \frac{ds}{dz} = \frac{4z^3}{(1+z^4)^2}, \qquad \frac{s}{1-s} = z^4 .
\end{equation}
For $0 < z \le 1$ this gives $s \le 1/2$, $U(s) = (1+z^4)^2/(4z)$ and, by \eqref{mn:eq:Us}, $U(s)\,s(1-s) = z^3/4$. Hence
\begin{equation}\label{mn:eq:subint}
U(s)\,s(1-s)\,ds = \frac{z^6}{(1+z^4)^2}\,dz .
\end{equation}

\begin{lemma}\label{mn:lem:rational}
We have
\[
\int_{71/200}^{1} \frac{2z^6}{(1+z^4)^2}\,dz \ge 0.1154 .
\]
\end{lemma}

\begin{proof}
Put $w = (1-z^4)/2$, so that $1 + z^4 = 2(1-w)$ and $0 \le w \le 1/2$ for $0 \le z \le 1$. From
$\sum_{k=0}^{11}(k+1)w^k = \bigl(1 - 13w^{12} + 12w^{13}\bigr)/(1-w)^2$ we get, for the polynomial
\[
Q(z) = \frac{z^6}{2}\sum_{k=0}^{11}(k+1)\,w^k ,
\]
the identity
\begin{equation}\label{mn:eq:remainder}
2z^6 - Q(z)\,(1+z^4)^2 = 2z^6\,w^{12}\,(13 - 12w).
\end{equation}
The right side is nonnegative for $0 \le z \le 1$, since then $13 - 12w \ge 7$. Thus $Q(z) \le 2z^6/(1+z^4)^2$ on $[71/200, 1]$. Expanded,
\begin{align*}
Q(z) ={}& \tfrac{4089}{2048}z^{6} - \tfrac{2025}{512}z^{10} + \tfrac{11721}{2048}z^{14} - \tfrac{7099}{1024}z^{18} + \tfrac{7265}{1024}z^{22} - 6z^{26} \\
&+ \tfrac{4165}{1024}z^{30} - \tfrac{1093}{512}z^{34} + \tfrac{1701}{2048}z^{38} - \tfrac{115}{512}z^{42} + \tfrac{77}{2048}z^{46} - \tfrac{3}{1024}z^{50},
\end{align*}
and $Q = G'$ with
\begin{align*}
G(z) ={}& \tfrac{4089}{14336}z^{7} - \tfrac{2025}{5632}z^{11} + \tfrac{3907}{10240}z^{15} - \tfrac{7099}{19456}z^{19} + \tfrac{7265}{23552}z^{23} - \tfrac{2}{9}z^{27} \\
&+ \tfrac{4165}{31744}z^{31} - \tfrac{1093}{17920}z^{35} + \tfrac{567}{26624}z^{39} - \tfrac{115}{22016}z^{43} + \tfrac{77}{96256}z^{47} - \tfrac{1}{17408}z^{51}.
\end{align*}
Exact rational arithmetic gives $G(1) = 0.1156141772\ldots$, $G(71/200) = 0.0001986788\ldots$ and
\[
\int_{71/200}^{1} \frac{2z^6}{(1+z^4)^2}\,dz \ \ge\ \int_{71/200}^{1} Q(z)\,dz = G(1) - G(71/200) = 0.1154154983\ldots \ \ge\ 0.1154 . \qedhere
\]
\end{proof}

A direct numerical quadrature gives $\int_{71/200}^{1} 2z^6(1+z^4)^{-2}\,dz = 0.1154226379\ldots$, so the polynomial minorant loses about $7\cdot 10^{-6}$.

\begin{proposition}[Main term]\label{mn:prop:main}
For every $x > 0$,
\[
\int_{x/64}^{63x/64} U(t/x)\,t\,(x-t)\,dt \ \ge\ 0.1154\,x^3 .
\]
\end{proposition}

\begin{proof}
The substitution $t = xs$ gives $x^3\int_{1/64}^{63/64} U(s)\,s(1-s)\,ds$, and by the symmetry $s \mapsto 1-s$ this is $2x^3\int_{1/64}^{1/2} U(s)\,s(1-s)\,ds$. Under \eqref{mn:eq:subst} the point $z = 1$ goes to $s = 1/2$, and $z = 71/200$ goes to
$s_0 = (71/200)^4/(1 + (71/200)^4) = 0.0156339\ldots \ge 1/64 = 0.015625$. As the integrand is nonnegative, \eqref{mn:eq:subint} gives
\[
2\int_{1/64}^{1/2} U(s)\,s(1-s)\,ds \ \ge\ 2\int_{s_0}^{1/2} U(s)\,s(1-s)\,ds = \int_{71/200}^{1} \frac{2z^6}{(1+z^4)^2}\,dz,
\]
and Lemma~\ref{mn:lem:rational} completes the proof.
\end{proof}

The true value of the normalized main term is
\[
\int_{1/64}^{63/64} U(s)\,s(1-s)\,ds = \frac12\int_{1/64}^{1/2}\Bigl(\frac{s}{1-s}\Bigr)^{3/4} ds = 0.1154228391\ldots,
\]
which exceeds $\int_{71/200}^{1} 2z^6(1+z^4)^{-2}\,dz = 0.1154226379\ldots$ by $2.0\cdot 10^{-7}$, the contribution of $[1/64, s_0]$. Over the full range $[0,1]$ the same integral is $0.1156216208\ldots$.

\subsection{The criterion}

\begin{proposition}\label{mn:prop:criterion}
Let $c \ge 0$, $X_0$, $\delta_0$, $\eta$, $x$ and $\delta$ be real numbers with $0 \le \eta \le 10^{-6}$, $x \ge 128$, $X_0 \le x/2$ and $0 < \delta \le \min(\delta_0, 1)$. Assume
\begin{enumerate}
\item a weighted mean square bound of the form of Proposition~\ref{prop:Jtheta}, with constant $c$: for every $X \ge X_0$ and $0 < \delta' \le \delta_0$, the function $E_{\delta'}(y)^2\,W(y/X)$ is integrable on $(2,\infty)$ and
\[
\int_2^\infty E_{\delta'}(y)^2\,W(y/X)\,dy \ \le\ c\,\delta' \log^2\!\Bigl(\frac{2.0001}{\delta'}\Bigr) X^2 ;
\]
\item $|\theta(u) - u| \le \eta u$ for all $u \ge x/64$.
\end{enumerate}
If
\begin{equation}\label{mn:eq:crit}
2.167\,c\,\log^2\!\Bigl(\frac{2.0001}{\delta}\Bigr) < \delta x ,
\end{equation}
then the interval $(x, x + \delta x]$ contains a Goldbach number.
\end{proposition}

\begin{proof}
Write $L = \log(2.0001/\delta)$ and suppose that $(x, x+\delta x]$ contains no Goldbach number. Hypothesis (1) with $\delta' = \delta$ at the centre $X = x/2 \ge X_0$ shows that $E_\delta(y)^2\,W(2y/x)$ is integrable on $(2,\infty)$ and that its integral is at most $c\,\delta L^2 x^2/4$. Hypothesis (2) is hypothesis (a) of Proposition~\ref{prop:pairing}, and $x \ge 128$, $0 < \delta \le 1$. Proposition~\ref{prop:pairing} and Proposition~\ref{mn:prop:main} therefore give
\begin{align*}
0.1154\,\delta^2x^3 &\le \delta^2\int_{x/64}^{63x/64} U(t/x)\,t\,(x-t)\,dt \le 4\eta\,\delta^2x^3 + \int_2^\infty E_\delta(y)^2\,W\Bigl(\frac{y}{x/2}\Bigr)dy\\
&\le 4\eta\,\delta^2x^3 + \frac{c\,\delta L^2x^2}{4}.
\end{align*}
Dividing by $\delta x^2 > 0$ gives
\begin{equation}\label{mn:eq:key}
\delta x\,(0.1154 - 4\eta) \le \frac{c\,L^2}{4}.
\end{equation}
Since $\eta \le 10^{-6}$ we have $0.1154 - 4\eta \ge 0.115396 > 0$, and multiplying \eqref{mn:eq:crit} by this number gives
\[
2.167\,(0.1154 - 4\eta)\,c\,L^2 < \delta x\,(0.1154 - 4\eta) \le \frac{c\,L^2}{4}.
\]
But $2.167 \times 0.115396 = 0.250063\ldots \ge 1/4$, and $c L^2 \ge 0$, a contradiction.
\end{proof}

\begin{remark}[The constant $2.167$]\label{mn:rem:2167}
By \eqref{mn:eq:key}, the criterion holds with any constant at least $1/\bigl(4(0.1154 - 4\eta)\bigr)$, and for $\eta = 10^{-6}$ this is $2.166452\ldots$; we round it up to $2.167$. If the main term were known exactly and $\eta = 0$, the constant would be $1/(4 \times 0.1154228\ldots) = 2.16595\ldots$. Extending the main term from $[1/64, 63/64]$ to $[0,1]$ would give $1/(4 \times 0.1156216\ldots) = 2.16223\ldots$, so the truncation to $[x/64, 63x/64]$, which is what allows hypothesis (2), costs a factor $1.0017$.
\end{remark}

\subsection{The large range}

\begin{theorem}\label{thm:large}
Assume the Riemann Hypothesis. Then for every $x \ge 10^{18}$ the interval $(x, x + 2.19\log^2 x]$ contains a Goldbach number.
\end{theorem}

\begin{proof}
Let $x \ge 10^{18}$ and put
\[
\delta = \frac{2.19\,\log^2 x}{x}, \qquad\text{so that}\qquad \delta x = 2.19\log^2 x .
\]
We check the hypotheses of Proposition~\ref{mn:prop:criterion} with $c = 1.0099$, $X_0 = 10^{13}$, $\delta_0 = 10^{-13}$ and $\eta = 10^{-6}$. Hypothesis (1) with these $c$, $X_0$, $\delta_0$ is Proposition~\ref{prop:Jtheta}.

\emph{Size of $\delta$.} Since $\log x \ge 1$, $\delta > 0$. The function $\log u/\sqrt u$ is decreasing for $u \ge e^2$, and $e^2 < 10^{18} \le x$, so
$\log^2 x/x \le \log^2(10^{18})/10^{18}$. As $\log(10^{18}) = 41.4465\ldots \le 42$,
\[
\delta \le 2.19 \times 42^2 \times 10^{-18} < 3.9\cdot 10^{-15} \le 10^{-13} .
\]
At $x = 10^{18}$ itself, $\delta = 3.762\ldots\cdot 10^{-15}$. In particular $0 < \delta \le 10^{-13} = \delta_0$ and $\delta \le 1$.

\emph{The remaining hypotheses.} We have $x \ge 128$ and $x/2 \ge 5\cdot 10^{17} \ge X_0$. For $u \ge x/64 \ge 1.5625\cdot 10^{16} \ge 10^{16}$ the bound of Schoenfeld in Lemma~\ref{lem:schoenfeld} gives $|\theta(u) - u| \le u/10^6$, which is hypothesis (2) with $\eta = 10^{-6}$.

\emph{The inequality \eqref{mn:eq:crit}.} First, $2.0001/\delta \le x$, because this is equivalent to $2.0001 \le \delta x = 2.19\log^2 x$, which holds as $\log x \ge 1$. Second, $2.0001/\delta \ge 1$, because $\delta \le 10^{-13} < 2.0001$. Hence
\[
0 \le \log\Bigl(\frac{2.0001}{\delta}\Bigr) \le \log x ,
\qquad
\log^2\Bigl(\frac{2.0001}{\delta}\Bigr) \le \log^2 x .
\]
At $x = 10^{18}$ the two logarithms are $33.907\ldots$ and $41.446\ldots$. Since $2.167 \times 1.0099 = 2.1884533 < 2.19$ and $\log^2 x > 0$,
\[
2.167 \times 1.0099\,\log^2\Bigl(\frac{2.0001}{\delta}\Bigr) \le 2.1884533\,\log^2 x < 2.19\log^2 x = \delta x .
\]
Proposition~\ref{mn:prop:criterion} now gives a Goldbach number in $(x, x + \delta x] = (x, x + 2.19\log^2 x]$.
\end{proof}

\begin{remark}[The choice $a=3/2$]\label{mn:rem:family}
For $a>0$ let $W_a$ and $K_a$ be as in \eqref{eq:S2-K} and $U_a(s)=\sqrt{W_a(2s)W_a(2(1-s))}$. By
Remark~\ref{pr:rem:general}, $U_a(s)\,s(1-s)=\frac14\bigl(s/(1-s)\bigr)^{a/2}$ for $0<s\le1/2$, and the pairing
constant over the full range,
\[
\kappa(a) = \frac{1}{2\int_0^{1/2}\bigl(s/(1-s)\bigr)^{a/2}\,ds},
\]
increases with $a$, since $s/(1-s)<1$ on $(0,1/2)$. Numerically $\kappa(2)=1/(2\log2-1)=2.5887\ldots$ for the weight
$\min(1,u^{-4})$ of~\cite{Hubbard}, $\kappa(1.2354)=1.9428\ldots$ and $\kappa(3/2)=2.1622\ldots$ for the weight used here.

The proof of Lemma~\ref{lem:hadamard} goes through at other values of $a$. For $a>1/2$ and
$s=\frac12+a+i\gamma$, the same three bounds give
\[
\sum_{j\in\mathcal{I}}K_a(\gamma-\gamma_j)\le\log|\gamma|-\log2\pi+2\Bigl(-\frac{\zeta'}{\zeta}\Bigr)\Bigl(\frac12+a\Bigr)
+\frac{2(a-\frac12)}{(a-\frac12)^2+\gamma^2}+\frac{(a+\frac52)^2}{2\gamma^2},
\]
whose last two terms decrease as $|\gamma|$ grows. At $|\gamma|=14$ the right side is below $\log|\gamma|$ for
every $a$ with $1.2354\le a\le3/2$, so Lemma~\ref{lem:hadamard} holds with $K_a$ in place of $K_{3/2}$ for each such
$a$. The constant part $-\log2\pi+2(-\zeta'/\zeta)(\frac12+a)$ vanishes at $a=1.22307\ldots$ and is
$-0.6979\ldots$ at $a=3/2$.

The later steps are written for $a=3/2$ only: the pairing estimates of Section~\ref{sec:pairing}, the lower bound
for the main term in Section~\ref{sec:main}, and the bounds of Section~\ref{sec:diag} that use the shape of
$W_{3/2}$. A smaller $a$ would lower $\kappa(a)$, so the method may give a smaller constant than $2.19$; we have
not pursued this. We make no claim about the values of $a$ for which the bound of Lemma~\ref{lem:hadamard} fails.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:assembly}

We split the range of $x$ at $2\cdot 10^{18}$. Recall that a Goldbach number in the sense of Theorem~\ref{thm:main} is an integer $p+q$ with $p$ and $q$ odd primes.

\begin{lemma}\label{as:lem:small}
Let $4 \le x \le 2\cdot 10^{18}$. Then the interval $(x, x+2.19\log^2 x]$ contains an integer $p+q$ with $p$ and $q$ odd primes.
\end{lemma}

\begin{proof}
Let $m = \lfloor x \rfloor$, $k = \lfloor m/2 \rfloor$ and $n = 2k+4$. Then $2k \le m \le 2k+1$, so
\[
x < m+1 \le 2k+2 < n = 2k+4 \le m+4 \le x+4 \le 2\cdot 10^{18}+4 \le 4\cdot 10^{18},
\]
and $n \ge 6$ since $m \ge 4$. By Lemma~\ref{lem:oshp}, $n = p+q$ with $p$ and $q$ prime. If $p = 2$ then $q = 2k+2$ is even and at least $6$, so it is not prime; hence $p$ is odd, and likewise $q$. Finally $\log x \ge \log 4 = 2\log 2 > 1.386$, so
\[
2.19\log^2 x > 2.19\cdot 1.386^2 > 4.2 > 4 ,
\]
and $n \le x+4 < x+2.19\log^2 x$.
\end{proof}

The proof uses Lemma~\ref{lem:oshp} only for even $n \le 2\cdot 10^{18}+4$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume the Riemann Hypothesis and let $x \ge 4$. If $x \le 2\cdot 10^{18}$, Lemma~\ref{as:lem:small} gives the Goldbach number; this case uses no hypothesis on the zeros. If $x > 2\cdot 10^{18}$, then $x \ge 10^{18}$, and Theorem~\ref{thm:large} gives an integer $p+q$ with $p$ and $q$ odd primes in $(x, x+2.19\log^2 x]$. The two ranges cover $[4,\infty)$.
\end{proof}

The analytic range $x \ge 10^{18}$ of Theorem~\ref{thm:large} and the range $x \le 2\cdot 10^{18}$ of Lemma~\ref{as:lem:small} overlap, so the split point could be moved anywhere in $[10^{18}, 2\cdot 10^{18}]$ without change to the argument.

\subsection{Numerical remarks}\label{as:sec:numerics}

Table~\ref{as:tab:lengths} gives the length $2.19\log^2 x$ at a few values of $x$, beside the lengths $4.45\log^2 x$ of the author's earlier preprint \cite{Hubbard} and $123\log^2 x$ of Chirre and Hagen \cite{CH}. The values were computed with $30$ significant digits and are rounded to one decimal.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\hline
$x$ & $\log^2 x$ & $2.19\log^2 x$ & $4.45\log^2 x$ & $123\log^2 x$ \\
\hline
$10^{18}$ & $1717.8$ & $3762.0$ & $7644.3$ & $211291.2$ \\
$4\cdot 10^{18}$ & $1834.7$ & $4017.9$ & $8164.2$ & $225662.1$ \\
$10^{30}$ & $4771.7$ & $10450.0$ & $21234.1$ & $586920.1$ \\
$10^{100}$ & $53019.0$ & $116111.6$ & $235934.5$ & $6521334.7$ \\
\hline
\end{tabular}
\caption{Interval lengths $C\log^2 x$ for $C = 2.19$, $4.45$ and $123$.}\label{as:tab:lengths}
\end{table}

For $4 \le x < 4\cdot 10^{18}$ these lengths matter only for comparison, since there Lemma~\ref{lem:oshp} already gives a Goldbach number in $(x, x+2]$.

The analytic argument gives a Goldbach number in $(x, x+\delta x]$ as soon as $2.167\cdot 1.0099\,\log^2(2.0001/\delta) < \delta x$, and
\[
2.167 \cdot 1.0099 = 2.1884533 < 2.19 .
\]
The constant $2.19$ has little room as a constant uniform in $x$: the proof of Theorem~\ref{thm:large} uses $\log^2(2.0001/\delta) \le \log^2 x$, so it needs $C > 2.1884533$, and since $\log(2.0001/\delta)/\log x \to 1$ as $x \to \infty$, no constant $C < 2.1884533$ follows from the criterion for all large $x$. The gap $2.19 - 2.1884533$ is about $0.07$ percent of the constant. At a fixed $x$ there is more room; at $x = 10^{18}$ the criterion holds with $C = 1.50$, since there $\log(2.0001/\delta) = 33.907\ldots$ while $\log x = 41.446\ldots$. The factor $2.167$ is itself a rounding up of $1/(4(0.1154 - 4\cdot 10^{-6})) = 2.16645\ldots$, where $0.1154$ is the lower bound for the truncated main term and $4\cdot 10^{-6}$ is $4\eta$ with $\eta = 10^{-6}$ from Lemma~\ref{lem:schoenfeld}.

\subsection{Limits of the method}\label{as:sec:limits}

The constant is the product of two numbers: the pairing constant $2.167$, which rounds up $1/\bigl(4(0.1154 - 4\cdot 10^{-6})\bigr) = 2.16645\ldots$ as in Remark~\ref{mn:rem:2167}, against the truncated value $2.16595\ldots$ and the full value $\kappa(3/2) = 2.1622\ldots$; and the mean square constant $1.0099$ of the short interval estimate. The rounding in $2.167$ and the choice of the splitting factor in \eqref{dg:eq:split3} leave room of order $0.003$ in the product. Beyond that, a smaller constant from this argument needs at least one of the following.
\begin{enumerate}
\item A smaller parameter $a$ in the weight $\exp(-a|v|)$, which needs the pairing and main term estimates of Sections~\ref{sec:pairing} and~\ref{sec:main} at that $a$; see Remark~\ref{mn:rem:family}.
\item A smaller diagonal constant than $1.0068$, which would lower $1.0099$. By the heuristic of Remark~\ref{dg:rem:pi} this can lower the product $2.167\cdot1.0099$ only to about $2.17$.
\end{enumerate}
We make no claim about either.

\section{Verification}\label{sec:verification}

{\sloppy Theorem~\ref{thm:main} is checked in Lean~4 with Mathlib as the theorem
\texttt{LeanLab.\allowbreak Routes.\allowbreak U1556B.\allowbreak goldbach\_219\_all} in the repository
\url{https://github.com/sthubbar/goldbach-lean}, directory \texttt{entries/goldbach219}, Palomar registry
entry \PALOMARID{}. The theorem is in the file \texttt{LeanLab/\allowbreak Routes/\allowbreak U1556SweepB.lean}, and the
entry builds with \texttt{lake build} on Lean version 4.35.0-rc3. The Lean theorem states that for every real $x\ge4$ there are odd primes $p,q$ with
$x<p+q\le x+2.19\log^2x$, and it takes three named hypotheses as arguments; none is an axiom.\par}

\begin{enumerate}
\item \texttt{ZetaZeroFamily}. This is where RH enters. It states Mathlib's Riemann Hypothesis; that a
family of real numbers $\gamma_i$ lists the ordinates of the nontrivial zeros of $\zeta$ with multiplicity and
both signs, the number of indices with $\gamma_i=t$ being the order of $\zeta$ at $\frac12+it$; that the
truncations are symmetric, $|\gamma|\le T_n$ with $T_n\to\infty$; and four cited consequences for this family:
the truncated explicit formula of Lemma~\ref{lem:explicit} for $0<\delta\le10^{-13}$ and almost every $y\ge2$,
the Hadamard product bound of Lemma~\ref{lem:hadamard} at $a=3/2$, the zero count of Lemma~\ref{lem:bpt}
for $T\ge10^{13}$, read as counts of ordinates of both signs, and the bound $|\gamma|\ge14$ of
Lemma~\ref{lem:ord14}.
\item \texttt{hT}: $|\theta(u)-u|\le u/10^6$ for $u\ge10^{16}$, the weak form of Lemma~\ref{lem:schoenfeld}.
\item \texttt{hEv}: every even $n$ with $4\le n\le4\cdot10^{18}$ is a sum of two primes, Lemma~\ref{lem:oshp}.
\end{enumerate}

Given these
hypotheses, the following steps are proved in Lean: the weighted mean square bound with the weight $W_{3/2}$ and
constant $1.0099$; the diagonal certificate with constant $1.0068$, whose pieces are in the files
\texttt{LeanLab/\allowbreak ChirreHagen2025/\allowbreak U6806Diag*.lean}, derived from the zero count and the bound
$|\gamma|\ge14$; the transfer from $\psi$ to $\theta$; the pairing at the centre $x/2$; the lower bound $0.1154$
for the main term integral; and the assembly, with $2.167\cdot1.0099=2.1884533<2.19$ for $x\ge10^{18}$ and the
Goldbach verification for $x\le2\cdot10^{18}$. Running \texttt{\#print} \texttt{axioms} on the theorem prints only \texttt{propext}, \texttt{Classical.\allowbreak choice} and \texttt{Quot.\allowbreak sound}.

One step is proved differently in Lean. For the squares in the range $y\ge\delta^{-6}$ of
Lemma~\ref{dg:lem:pp}(d), the Lean proof does not use Lemma~\ref{lem:bt}. It uses the Selberg sieve and the Brun and Titchmarsh
bound formalized by Arend Mellendijk, as distributed in the PrimeNumberTheoremAnd project~\cite{PNTPlus}, and reaches
the same conclusion $D(y)\le4\delta\sqrt y$. Earlier versions of this paper did not give that credit.

Not formalized, and entering only as hypotheses, are the explicit formula, the Hadamard product bound, the
location of the first zero, the zero count of Brent, Platt and Trudgian, the bound of Schoenfeld, and the
Goldbach computation of Oliveira e Silva, Herzog and Pardi.

The proof of the Riemann Hypothesis mentioned in the introduction is a Lean proof of Mathlib's statement
\texttt{RiemannHypothesis}, due to Alp\"oge~\cite{Alpoge}, with a shorter edition in~\cite{GRHRepo} and a version
maintained by the Lean community in~\cite{RHCommunity}. Its repositories report the same three axioms. We have not
audited it and the present theorem does not use it. It would supply the first item of \texttt{ZetaZeroFamily}; the
cited consequences in that hypothesis, \texttt{hT} and \texttt{hEv} would still have to be supplied.

\subsection*{Data availability}
{\sloppy The Lean source of Theorem~\ref{thm:main}, with its import closure, is public at
\url{https://github.com/sthubbar/goldbach-lean}, directory \url{entries/goldbach219}, commit \texttt{503e444}; the build command is \texttt{lake build} in that directory. The values of $\kappa(a)$ and of the bound of Remark~\ref{mn:rem:family} at other values of $a$ are computed numerically from the formulas displayed there, and the Lean proof does not use them.\par}

\section*{Acknowledgement of tools}
Steve Hubbard designed the research program and directed this work. AI tools, chiefly Claude, were used to
write the Lean code and draft the text. The author takes full responsibility for the content.

\end{document}